\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\author{Sultan Zhanakhmetov\\[2pt]
\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\\[-1pt]
\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID: 0009-0001-4191-7689}}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf1}
\newcommand{\eps}{\varepsilon}

\newcommand{\arctanh}{\operatorname{arctanh}}
\newcommand{\F}{\mathcal F}
\newcommand{\Zs}{\mathcal Z}
\newcommand{\Kq}{\mathcal K_q}
\newcommand{\dd}{\,d}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ii}{\mathrm i}
\newcommand{\rr}{\mathfrak r}
\newcommand{\pa}{\mathcal A}
\newcommand{\pb}{\mathcal B}
\newcommand{\up}{U_1}
\newcommand{\lo}{L_1}
\newcommand{\sg}{\sigma_3}
\newcommand{\NN}{\mathcal N}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\diag}{\operatorname{diag}}
\title{Eigenvalue asymptotics for Fourier sampling\\on uniform and nonuniform grids}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study individual eigenvalues of the sinc Gram matrix for $n$ samples in a frequency band of length $bn$. For increasing bi-Lipschitz grids we determine the exponential rate $S$ as the derivative of the minimum logarithmic energy of two constrained charges. It vanishes up to the integral of the smaller of the two density bounds. For analytic midpoint grids with a regular four-edge equilibrium and strict saturation we obtain
\[
 \lambda_k=\exp\left(-nS(q)+2\int\log(\chi\circ\varphi^{-1})\dd\omega_q\right)
 (1+O(n^{-1})),\qquad q=(k-1/2)/n,
\]
where $\chi$ is the amplitude relative to the quadrature normalization. The proof uses a discrete Riemann--Hilbert problem and a contour count that fixes the absolute index. For uniform grids we recover Slepian's rate and give a second proof of the unweighted relative estimate using a circular ensemble. An example shows that the local edge conditions alone allow extra contacts.
\end{abstract}
\part*{I. The exponential rate}
\section{Sampling and the spectral law}
How many directions in a band-limited sampling problem have exponentially small gain? For a uniform grid the relevant matrix is the discrete prolate matrix. For a variable mesh the local sampling density may cross the bandwidth several times. We obtain a formula which requires no assumption on the number of crossings or on the topology of the regions where the equilibrium constraints are inactive.

Let $\varphi:[0,1]\to\Delta$ be increasing and bi-Lipschitz onto a compact interval. Write $g=(\varphi^{-1})'$ almost everywhere on $\Delta$, zero elsewhere. Thus $\int g=1$ and $g$ is bounded above and bounded away from zero on $\Delta$ almost everywhere. Put
\[
 t_i=(i+1/2)/n,\quad x_i=\varphi(t_i),\quad 0\le i<n,\qquad
 B=bn,\quad b>0 .
\]
Take $d_i>0$, possibly depending on $n$, with $\max_i|\log d_i|=o(n)$. For instance one can take $d_i=\chi(t_i)\sqrt{\varphi((i+1)/n)-\varphi(i/n)}$ for $\chi$ bounded above and away from zero. Let
\begin{equation}\label{matrix}
 A_n=\left[d_i d_j\frac{\sin\pi B(x_i-x_j)}{\pi(x_i-x_j)}\right]_{i,j=0}^{n-1},
 \qquad (A_n)_{ii}=Bd_i^2 .
\end{equation}
This is the Gram matrix of $d_i e^{2\pi\mathrm i x_i\xi}$ on $[-B/2,B/2]$. Its eigenvalues $\lambda_1\ge\cdots\ge\lambda_n$ are positive by linear independence, which follows by differentiation at zero and the Vandermonde determinant.

\subsection{Two density constraints}
Put $u(x)=(x-\mathrm i)^{-1}$ and $u(\infty)=0$. Its range on the compactified line is a circle $\Gamma$ of diameter one. We identify measures with their images under $u$ when integrating on $\Gamma$. Define
\[
 \Kq=\{(\mu,\nu):0\le\mu\le g\,dx,\ 0\le\nu\le b\,dy,\
 \mu(\R)=\nu(\R)=q\},\qquad 0<q<1,
\]
\begin{equation}\label{energy}
 \F(q)=\inf_{\Kq}\mathcal I(\mu-\nu),\quad
 \mathcal I(\sigma)=\iint_{\Gamma^2}-\log|z-w|\dd\sigma(z)\dd\sigma(w).
\end{equation}
The mixed integral is finite. An infinite self-energy of $\nu$ gives value $+\infty$. For finite logarithmic moments neutrality permits use of the ordinary real-line kernel by
\begin{equation}\label{distance}
 |u(x)-u(y)|=|x-y|\,|u(x)|\,|u(y)|.
\end{equation}
We use \eqref{energy} even when the separate real-line terms would diverge. As in \cite{Z20}, $\Zs_{n,k}$ denotes a sum of principal minors and $S$ is a spectral rate. Here $\F$ is the optimal energy of the signed charge at selected mass $q$.

\begin{theorem}\label{main}
The minimum in \eqref{energy} is attained. The function $\F$ is convex and $C^1$ on $(0,1)$. Write $S=\F'$ and $q_*=\int_\Delta\min(g(x),b)\dd x$.
For each compact $D\subset(0,1)$,
\begin{equation}\label{law}
 \sup_{k/n\in D}\left|-\frac1n\log\lambda_k(A_n)-S(k/n)\right|\longrightarrow0
\end{equation}
whenever the index set is nonempty. For $0<q<1$, $S(q)=0$ if $q\le q_*$ and $S(q)>0$ if $q>q_*$. On $(q_*,1)$ the function $S$ is strictly increasing.
\end{theorem}

\begin{corollary}\label{stable}
For fixed $b$ the rate depends only on $g$. The same conclusions hold if the nodes are moved by $o(1)$ uniformly and the new increasing array has spacing at least $c/n$ for some fixed $c>0$.
\end{corollary}

\begin{corollary}\label{count}
For $\eta>0$ put $q(\eta)=\sup\{q\in(0,1):S(q)<\eta\}$. Then
\[
 \#\{k:\lambda_k(A_n)>e^{-n\eta}\}=nq(\eta)+o(n).
\]
If $0<\eta<S(1-)$ this is the unique solution of $S(q)=\eta$. For $\eta\ge S(1-)$ take $q(\eta)=1$.
\end{corollary}
For example, if $g\le b$ almost everywhere there is no positive interior rate. The count does not estimate the last eigenvalue.

Part II determines the prefactor on a smaller class of grids. Theorem~\ref{precise} has a relative error of order $1/n$ and fixes the index shift even when a positive analytic amplitude is present. Theorem~\ref{main} requires no four-edge assumption. Appendix~\ref{critical} explains the strict inequality used in Part II. Appendix~\ref{relative} gives an independent circular ensemble proof for the unweighted uniform case.

\subsection{Earlier work and approach}
Slepian \cite[Sections 2.4--2.5]{Sl} derived the exponential law for the uniform grid. Section~\ref{uniform} identifies the action obtained here with his integral. No novelty is claimed for that rate. Bronez \cite{Br} studied spectral estimation at irregular sampling locations using generalized prolate sequences. Karnik, Romberg and Davenport \cite{KRD} give nonasymptotic bounds for prolate spectra. Gomez, Huber and Mayeli \cite{GHM} address transition bounds for multiband prolate matrices. Jebalia and Souabni \cite{MS} treat random kernel matrices, including the sinc kernel. Our question concerns deterministic locations, a single band of length proportional to sample size and individual eigenvalues on the exponential scale.

Upper constraints in logarithmic equilibrium occur in the study of discrete orthogonal polynomials \cite{Ra,DS}. A close analogue with two discrete sets is the third Zolotarev problem studied by Beckermann and Gryson \cite{BeGr}. Their constrained equilibrium describes rational separation on symmetric discrete sets. In our problem the two sets are the sample nodes and a shifted Shannon lattice. In the weighted Cauchy problem of \cite{Z20} there is one set of available nodes. We sum over subsets of both sets, and their limiting densities constrain opposite charges. The proof uses no asymptotic theorem from \cite{Z20}. The distinction between the full auxiliary lattice and its selected subset is important. Only the latter has mass $q$.

The passage from determinants to individual eigenvalues has precedents in the theory of integrable operators. Bothner \cite{Both} obtains fixed-index eigenvalue asymptotics from gap probabilities for the Airy and Bessel kernels. Azimifard \cite{Az} studies the continuous sine kernel, including tail quantiles at thresholds whose log odds grow at most logarithmically in the bandwidth. In Part II the index grows proportionally to the sample size and the relevant thresholds are exponentially small.

\subsection*{Notation shared by both parts}
\begin{center}\small
\begin{tabular}{@{}p{.28\linewidth}p{.65\linewidth}@{}}
\toprule
Symbol & Meaning\\\midrule
$\Delta,\varphi,\psi,g$ & Sampling interval, grid map, inverse map and sampling density\\
$b,B=bn$ & Bandwidth per node and full bandwidth\\
$t_i,x_i,d_i,\chi$ & Midpoint, node, amplitude and analytic weight in Part II\\
$A_n,\lambda_k,\Zs_{n,k}$ & Gram matrix, eigenvalues in decreasing order from one, sum of principal minors of size $k$\\
$\mu,\nu,\sigma=\mu-\nu$ & Two positive charges of mass $q$ and their difference\\
$\F,S,q_*,U$ & Minimum energy, its derivative, threshold and potential\\
$A_-,x_-,x_+,A_+$ & Ordered edges of the regular equilibrium in Part II\\
$I,L,R$ & Central free interval and adjacent left and right intervals\\
$\pa,\pb,\Lambda$ & Two real period integrals and $2\pi\pb/\pa$\\
$\omega_q,W,\rho$ & Probability measure on $I$, weight correction and $k-1/2-nq$\\
$D_n(z),\NN$ & Spectral determinant and its logarithmic derivative in $\log z$\\
$Y,T,P_o,\mathcal R$ & Meromorphic solution, transformed unknown, outer solution and error matrix\\
\bottomrule
\end{tabular}
\end{center}
The index $k/n$ in Part I suffices on the logarithmic scale. The midpoint $(k-1/2)/n$ in Part II fixes a factor of order one. Auxiliary variables in the uniform computation and the appendices are local.

\section{An exact positive expansion}
For $s\in[0,1)$ let $y_m=(m+s)/B$, $m\in\mathbb Z$, avoiding the finitely many shifts for which some $x_i=y_m$. The functions $B^{-1/2}e^{2\pi\mathrm i y_m\xi}$ form an orthonormal basis on the frequency interval. The coefficient of the unweighted exponential at $x_i$ is
\[
 (-1)^m\frac{\sin\pi(Bx_i-s)}{\pi\sqrt B(x_i-y_m)}.
\]
For $I\subset\{0,\ldots,n-1\}$ and $J\subset\mathbb Z$ of size $k$ define
\[
 D(I,J)=\frac{\prod_{i<i'\in I}|x_i-x_{i'}|^2
 \prod_{j<j'\in J}|y_j-y_{j'}|^2}
 {\prod_{i\in I,j\in J}|x_i-y_j|^2}.
\]
Parseval's identity, Cauchy--Binet and the Cauchy determinant give
\begin{equation}\label{sum}
 \Zs_{n,k}=[z^k]\det(1+zA_n)
 =\sum_{|I|=k}\left(\prod_{i\in I}\frac{d_i^2\sin^2\pi(Bx_i-s)}{\pi^2B}\right)
 \sum_{|J|=k} D(I,J).
\end{equation}
Indeed, first truncate to $|m|\le R$. Each Gram minor converges by entrywise convergence and the sums of squares increase to the stated sums. The left side is independent of $s$. The logarithm of the product of $d_i^2/(\pi^2 B)$ is $o(n^2)$ uniformly in $I$. With $u_i=u(x_i)$, $v_j=u(y_j)$, identity \eqref{distance} gives
\[
 D(I,J)=\prod_{i\in I}|u_i|^2\prod_{j\in J}|v_j|^2\,\widehat D(I,J),
\]
where the hat means distances on $\Gamma$. Each variable has net exponent $2k-2(k-1)=2$ in the extracted factors.

\section{Compactness and the variational derivative}
In angular coordinates on $\Gamma$, for a real measure of finite energy,
\[
 \mathcal I(\sigma)=(\log 2)\sigma(\Gamma)^2+
 \sum_{\ell\ge1}\frac{|\widehat\sigma(\ell)|^2}{\ell},
 \qquad \widehat\sigma(\ell)=\int e^{-\mathrm i\ell t}\dd\sigma(t).
\]
Indeed expand $\log2-\log|1-r e^{\mathrm i t}|$ for $r<1$. These kernels are nonnegative and bounded by the limiting kernel minus $\tfrac12\log r$. Fatou's lemma and dominated convergence give the formula first for positive measures, then polarization gives it for differences (the sum of two finite-energy positive measures has finite energy by the series). Thus $\mathcal I^{1/2}$ is a norm by uniqueness of Fourier coefficients.

The weak closure of $\Kq$ on the circle is compact. In a limit the two upper bounds persist on each bounded real interval by testing with continuous functions of compact support. Only $\nu$ can acquire mass at the compactification point. Conversely such missing mass may be approximated outside arbitrarily large intervals using the remaining capacity $b\,dy-\nu$. A positive atom at the compactification point has infinite self-energy. Indeed the mixed term stays bounded since $\mu$ has uniformly bounded density in arc length, by compactness of $\Delta$ and $|u'(x)|=(1+x^2)^{-1}$.

For $M>0$ set $L_M(z,w)=\max(\log|z-w|,-M)$ and $\mathcal I_M=-\iint L_M\dd\sigma\dd\sigma$. In the mixed term the error of truncation is $O(e^{-M})$ uniformly on the closure, by integrating $\log^+(Ce^{-M}/r)$ in arc distance $r$ against the density bound. Thus the exact mixed integral is continuous there. Keeping it exact and truncating only the two self-energies gives increasing continuous functionals converging to $\mathcal I$. This proves lower semicontinuity. There is a finite competitor, for example $\mu=qg\,dx$ and $\nu=b\,dy$ on an interval of length $q/b$. The minimum is therefore attained without an atom at infinity. Also
\begin{equation}\label{min}
 \min_{\overline{\Kq}}\mathcal I_M\longrightarrow\F(q).
\end{equation}
For the increasing functionals take a converging subsequence of minimizers and compare first with each fixed smaller truncation level. The uniform mixed-term estimate then gives \eqref{min}.

\subsection{Contact points}
Convexity follows by mixing minimizers and using convexity of the squared norm. For a minimizing pair define
\[
 U(x)=-\int_\Gamma\log|u(x)-w|\dd(\mu-\nu)(w).
\]
This is continuous at every finite $x$ by local boundedness of the densities and separation from the distant tail. The closed sets $\supp\mu$ and $\supp(g\,dx-\mu)$ cover the connected interval $\Delta$ and are both nonempty. Choose a common point $x_*$. Similarly choose a finite point $y_*$ common to $\supp\nu$ and $\supp(b\,dy-\nu)$, using connectedness of $\R$. Put $\widetilde U=U-U(y_*)$.

Let $\alpha_r,\beta_r$ be the normalized restrictions of the two unused capacities to radius-$r$ neighborhoods of the respective points. For fixed $r>0$ these are finite-energy probabilities. Adding $\eps\alpha_r,\eps\beta_r$ is admissible at mass $q+\eps$ for all sufficiently small $\eps>0$. Hence
\[
 \F(q+\eps)\le\F(q)+2\eps\left(\int U\dd\alpha_r-\int U\dd\beta_r\right)+O_r(\eps^2).
\]
For subtraction use instead normalized restrictions of $\mu,\nu$ at the same points. Taking $\eps\downarrow0$ first and $r\downarrow0$ second gives
\[
 \F'_+(q)\le 2\widetilde U(x_*)\le\F'_-(q).
\]
Convexity gives the reverse ordering. Thus $S(q)=2\widetilde U(x_*)$ and the derivative is continuous by monotonicity and the intermediate value property of derivatives.

\subsection{Threshold and strict increase}
The minimum is zero exactly when $\mu=\nu$ is feasible, namely for $q\le q_*$. Convexity implies $S(q)>0$ for $q>q_*$ by comparison with the secant from $q_*$. If $S$ agreed at two distinct points above $q_*$, $\F$ would be affine there. Equality in convexity of the squared norm for the midpoint of the two minimizing charges forces the charges to coincide. Their energies would be equal, contradicting positivity of the slope. This proves strict increase without uniqueness of the two separate measures.

\section{The exponential scale of the minors}
Fix $q\in(0,1)$ and $k=\lfloor nq\rfloor$. In this section we allow any bounded increasing array with separation $\ge c/n$ and empirical probability measures converging weakly to $g\,dx$. Write
$\mu_n=n^{-1}\sum_{i\in I}\delta_{u_i}$ and
$\nu_n=n^{-1}\sum_{j\in J}\delta_{v_j}$.

\subsection{Upper estimate}
There are at most $2^n$ choices of $I$, and $|u_i|\le1$. Summing the factors that make the infinite expansion convergent costs at most
\[
 \sum_{|J|=k}\prod_{j\in J}|v_j|^2
 \le\left(\sum_{m\in\mathbb Z}(1+y_m^2)^{-1}\right)^k
 \le (2+\pi B)^k
\]
by comparison with the integral on each half-line. We claim that uniformly in $I,J,s$ and for sufficiently large fixed $M$,
\begin{equation}\label{upper}
 \log\left(\widehat D(I,J)\prod_{i\in I}\sin^2\pi(Bx_i-s)\right)
 \le -n^2\mathcal I_M(\mu_n-\nu_n)+Cn^2 e^{-M}+2kM+O(n\log n).
\end{equation}
For each $i$ choose a nearest lattice point $y_{m(i)}$. If selected, combine its inverse squared distance with the corresponding sine. Since the nearest point stays bounded, \eqref{distance} and
$|\sin\pi(Bx_i-s)|\le\pi B|x_i-y_{m(i)}|$
bound their product by $CB^2$. Each such pair uses its own sine even if the same lattice point is nearest to several nodes. Its truncated inverse-distance logarithm is nonnegative. Discard the remaining sines for the upper bound.

All other pairs have real distance at least $1/(2B)$. Let $a_0>0$ be a lower bound for $|u_i|$. If $|u_i-v_j|<e^{-M}<a_0/2$, then $|v_j|\ge a_0/2$, so the chordal distance dominates $(a_0^2/2)|x_i-y_j|$. Ordered by real distance, the remaining close pairs for fixed $i$ have distances at least $c_1\ell/n$ in the circle metric, $\ell=1,2,\ldots$. Their total truncation error is bounded by
\[
 2\sum_{\ell\ge1}\log^+(Cn e^{-M}/\ell)\le 2Cn e^{-M}
\]
by an integral comparison. Within each species replacing the logarithm by $L_M$ only increases it. Removing the two artificial diagonals adds $2kM$. This proves \eqref{upper}.

Every weak subsequential limit belongs to $\overline{\Kq}$ by domination by the full arrays on compact real intervals and the preceding compactification argument. Taking configurations within $1/n$ of the supremum of the normalized truncated expression and using continuity gives
\[
 \limsup n^{-2}\log\Zs_{n,k}\le-\min_{\overline{\Kq}}\mathcal I_M+Ce^{-M}.
\]
Now apply \eqref{min}.

\subsection{Lower estimate}
Start with a minimizing pair. Put $\delta_R=\nu(\{|y|>R\})$ and remove this tail. Replace it by $\beta_R=b\,dy$ on $[R,R+\delta_R/b]$, omitting the replacement for zero mass. This respects the constraint. The tail self-energy tends to zero by integrability of the nonnegative circle kernel. Its lower bound is $\delta_R^2\log(R/2)$ since both images have modulus at most $1/R$. On an interval of length $l$ the real-line energy of a uniform mass $\delta_R$ equals $\delta_R^2(3/2-\log l)$. By \eqref{distance},
\[
 \mathcal I(\beta_R)\le\delta_R^2(2\log R+\log(1/\delta_R)+C)=o(1).
\]
The norm triangle inequality proves convergence of the energies. Fix $R$ for now and denote the resulting second measure by $\nu_R$.

Choose $I$ using the original quantile cells: include $i$ precisely when the integer part of $n\mu((-\infty,x])$ increases between $\varphi(i/n)$ and $\varphi((i+1)/n)$. The increase before rounding is at most one. Thus there are exactly $k$ points and their normalized measure converges weakly to $\mu$. For the more general arrays allowed here with nodes in $\Delta$, the ordered nodes differ uniformly from $\varphi(t_i)$ by $o(1)$. Indeed the empirical distribution functions converge uniformly by monotonicity and continuity of the limit. Applying its continuous inverse on the interval gives the claim for nodes in $\Delta$. If nodes can lie outside $\Delta$, weak convergence alone may allow outliers. In that case the same selection still converges weakly, since the fraction outside $\Delta$ tends to zero by the closed-set bound on the two exterior closed rays.

Since $\int_0^1\log\sin^2\pi(a-s)\dd s=-2\log2$, choose a nonresonant shift with sine product at least $4^{-k}$. For $k>0$ the sum of logarithms is nonconstant and exceeds its mean on a set of positive measure. Next select $J$ by the same integer-part rule applied to $\nu_R$ on cells centered at $y_m$ of length $1/B$. Each increment is at most $nb/B=1$, giving exactly $k$ points and weak convergence uniformly in the shift.

On this fixed compact set, within each species the spacing is at least $c_R/n$ on the circle. The ordered-distance argument above bounds the loss on replacing truncated logarithms by actual ones by $C_R n^2e^{-M}$. For the mixed term the actual inverse-distance logarithm is at least the truncated one. Extracted one-point factors cost $O_R(n)$ in the logarithm. Keeping only this configuration in \eqref{sum}, we find
\[
 \liminf n^{-2}\log\Zs_{n,k}\ge-\mathcal I_M(\mu-\nu_R)-C_R e^{-M}.
\]
Letting first $M$ and then $R$ tend to infinity proves
\begin{equation}\label{bulk}
 n^{-2}\log\Zs_{n,\lfloor nq\rfloor}\longrightarrow-\F(q).
\end{equation}

\section{Individual eigenvalues}
The product of the largest $k$ eigenvalues bounds $\Zs_{n,k}$ from below, and multiplying that product by $\binom nk$ gives an upper bound. The error in its logarithm is at most $n\log2$. Hence the values
$-n^{-2}\sum_{j\le k}\log\lambda_j$ at $k=\lfloor nq\rfloor$ converge to $\F(q)$. Their piecewise linear interpolants on the grid $k/n$ are convex with consecutive slopes $-n^{-1}\log\lambda_k$.

On any compact subinterval of $(0,1)$ these slopes are bounded by secants taken between two fixed points strictly to the left and two strictly to the right, with all four points rounded down to the grid. The secants converge by \eqref{bulk}. Thus interpolation changes the step values by $O(1/n)$ locally and convergence is locally uniform by equicontinuity. Bounding each slope at its right endpoint by the left and right secants of length $h$, taking $n\to\infty$ and then $h\downarrow0$, proves \eqref{law} by uniform continuity of $S$ on a slightly larger interval. This completes Theorem~\ref{main}. The hypotheses used in Section~4 are preserved by the perturbations of Corollary~\ref{stable}, proving it as well.

For Corollary~\ref{count}, if $q(\eta)<1$, take fixed proportions strictly below and above this point. The corresponding rates straddle $\eta$ strictly, so monotonicity of eigenvalues brackets the count. Let the proportions approach $q(\eta)$. If $q(\eta)=1$, every fixed interior proportion gives a lower bound in the limit and the upper bound is $n$.

\section{Uniform grid and Slepian's action}\label{uniform}
For $\Delta=[-1/2,1/2]$, $g=1$, $d_i=n^{-1/2}$, the entries are
$\sin(\pi b(i-j))/(\pi(i-j))$ with diagonal $b$. We take $0<b<q<1$. Write
\[
 {h_0}=1/2,\quad \beta=\pi b/2,\quad s=\sin\beta,\quad c=\cos\beta,
 \]
\[ {x_+}=\kappa A_+,\quad {A_+}=\frac{{h_0}}{\sqrt{s^2+\kappa^2 c^2}},\quad 0<\kappa<1,
\]
with $x_-=-{x_+}$ and $A_-=-A_+$. In this section $s$ is unrelated to the lattice shift. We use the modulus convention
$K(\kappa)=\int_0^{\pi/2}(1-\kappa^2\sin^2 v)^{-1/2}\dd v$,
so the parameter in the convention of \cite{Z19} is $\kappa^2$.

\begin{proposition}\label{uniformprop}
The unique minimizing densities, with $\kappa$ chosen by $\int\mu=q$, are
\[
 \mu(x)=\begin{cases}
 \dfrac2\pi\arctan\left({\tan(\beta)}\sqrt{\dfrac{{A_+}^2-x^2}{{x_+}^2-x^2}}\right),& |x|<{x_+},\\
 1,&{x_+}\le |x|\le {h_0},\\
 0,&|x|>{h_0},
 \end{cases}
\]
\[
 \nu(x)=\begin{cases}
 b,& |x|\le {A_+},\\
 b-\dfrac2\pi\arctan\left({\tan(\beta)}\sqrt{\dfrac{x^2-{A_+}^2}{x^2-{x_+}^2}}\right),& |x|>{A_+} .
 \end{cases}
\]
The parameter is uniquely determined and
\begin{equation}\label{der}
 S(b)=0,\qquad S'(q)=\pi K(\sqrt{1-\kappa^2})/K(\kappa).
\end{equation}
\end{proposition}

\begin{proof}
We have $0<{x_+}<{h_0}<{A_+}$, $b<\mu<1$ in the central interval and $0<\nu<b$ outside $[A_-,A_+]$, with $\nu(x)=O(x^{-2})$. Define
\[
 r(z)=\sqrt{z^2-{x_+}^2}\sqrt{{A_+}^2-z^2},\qquad
 G(z)=r(z)\int_{{x_+}^2}^{{A_+}^2}
 \frac{\ind_{v<{h_0}^2}-b}{(z^2-v)\sqrt{(v-{x_+}^2)({A_+}^2-v)}}\dd v .
\]
The first root behaves as $z$ at infinity off the central cut, the second is positive at zero off the two exterior rays. For positive $x$ the upper boundary values of $r$ are $i|r|,|r|,-i|r|$ on the three successive regions. Substitute $l=\sqrt{(v-{x_+}^2)/({A_+}^2-v)}$. The upper limit corresponding to ${h_0}^2$ is ${\tan\beta}$ and $2\arctan(\tan\beta)-b\pi=0$, so $G(z)=O(z^{-2})$ at infinity. The integral becomes
\[
 2r(z)\left(\int_0^{\tan\beta}-b\int_0^\infty\right)
 \frac{\dd l}{z^2-{x_+}^2+(z^2-{A_+}^2)l^2}.
\]
For $x>0$, evaluation by the arctangent on the two cuts and by the logarithmic principal value in the gap gives
\[
 -\Im G_+(x)/\pi=\mu(x)-\nu(x),
\]
\[
 \Re G_+(x)=
 \begin{cases}
 \displaystyle\log\left|\frac{\sqrt{x^2-{x_+}^2}+{\tan(\beta)}\sqrt{{A_+}^2-x^2}}
 {\sqrt{x^2-{x_+}^2}-{\tan(\beta)}\sqrt{{A_+}^2-x^2}}\right|,&{x_+}<x<{A_+},\\
 0,&0<x<{x_+}\ \text{or}\ x>{A_+} .
 \end{cases}
\]
In the gap the pole at $v=x^2$ contributes imaginary part $-\pi(\ind_{x<{h_0}}-b)$. The real part is odd and the imaginary part even on the full line. The same primitive bounds $G$ at the four cut endpoints and gives at most logarithmic singularities at $\pm {h_0}$. Integrating on upper and lower semicircles with small indentations therefore yields $G(z)=\int(\mu-\nu)(x)\dd x/(z-x)$. Taking $iY G(iY)$ as $Y\to\infty$ gives equality of masses.

The real-line potential $U_0$ differs from $U$ by a constant. It is even and continuous, with derivative $-\Re G_+$ on each open smooth piece. It tends to zero at infinity by neutrality and the quadratic tail bound: after subtracting $\log|x|$ use dominated convergence for $|y|\le |x|/2$ and scale by $|x|$ on the tail. Hence it is zero on the exterior rays, equals a constant $H>0$ on the center and decreases strictly on $({x_+},{A_+})$. For increments from this pair to any admissible competitor of the same masses we have
\[
 \int(U_0-H)\dd\Delta\mu\ge0,\qquad -\int U_0\dd\Delta\nu\ge0,
\]
since each increment is nonpositive where its upper constraint is attained. Expanding the energy on the circle adds twice the sum of these terms and the squared norm of $\Delta\mu-\Delta\nu$. Equality requires $\Delta\mu=\Delta\nu$. On $[-{h_0},{h_0}]$ the latter increment is nonpositive and the former is supported there with zero mass. Thus both vanish. This proves uniqueness and $S=2H$ by the contact formula.

Set $a=2s^2-1$ and parametrize by $a<B_0<1$ via
\[
 {A_+}^2=(1+B_0)/(8s^2),\qquad {x_+}^2=(1-B_0)/(8c^2).
\]
Differentiating the two arctangents gives
\[
 \partial_{B_0}(\mu-\nu)=
 \frac{\ind_{|x|<{x_+}}-\ind_{|x|>{A_+}}}{8\pi sc\,|r(x)|},
 \qquad
 \frac{dq}{dB_0}=\frac{K(\kappa)}{4\pi sc {A_+}}.
\]
There are no jumps at moving boundaries. One may integrate first in the parameter at fixed $x$ and apply Fubini, since the inverse square-root singularities are integrable with uniformly bounded integrals on compact parameter ranges by $x={x_+}\sin v$ and $x={A_+}/\sin v$. The limiting central masses are $b$ and 1 at the two ends by dominated convergence. This proves the parameter assertion.

Put $c_q={A_+}/(2K(\kappa))$. The Cauchy transform of the charge derivative with respect to $q$ is $\pi c_q/r(z)$ by its jumps and decay, since the endpoint indentations now cost $O(\sqrt{\eps})$. Differentiate the potential difference between zero and a fixed point beyond ${A_+}$ locally in the parameter. The densities of the derivatives are locally bounded at both observation points, and $O(x^{-2})$ at infinity, justifying the logarithmic integrals by the same substitutions. Integrating the real part of the transform across the gap yields
\[
 S'(q)=2\pi c_q\int_{x_+}^{A_+}\frac{\dd x}{\sqrt{(x^2-{x_+}^2)({A_+}^2-x^2)}}
 =\pi\frac{K(\sqrt{1-\kappa^2})}{K(\kappa)}
\]
by $x^2={x_+}^2+({A_+}^2-{x_+}^2)\sin^2 v$.
\end{proof}

\subsection{Identification with the discrete prolate formula}
Slepian's eigenvalues are indexed from zero. For our index $k$ his index is $k-1$. Reflection in the complementary band in \cite[(13), (63)]{Sl} gives index $n-k$ and bandwidth $(1-b)/2$. In his notation the two endpoints in (43) and (47) are $a=-\cos(\pi b)$ and $B_0$. Put
\[
 P(x)=\sqrt{\left|\frac{x-B_0}{(x-a)(1-x^2)}\right|},\quad
 L_1=\int_{B_0}^1P(x)\dd x,\quad L_3=\int_a^{B_0}P(x)\dd x.
\]
Define $L_2,L_4$ on the same respective intervals with integrand $P(x)/|x-B_0|$. Then
\[
 \kappa^2=\frac{(1-B_0)(1+a)}{(1+B_0)(1-a)},\qquad
 (L_2,L_4)=\frac{2(K(\kappa),K(\sqrt{1-\kappa^2}))}{\sqrt{(1+B_0)(1-a)}}.
\]

Indeed $v=(1+a)(1-x)/((1-a)(1+x))$ changes the latter differential into
\[ \frac{|dv|}{\sqrt{(1+B_0)(1-a)v(1-v)|v-\kappa^2|}}. \]
Use $v=\kappa^2\sin^2 u$ and $v=1-(1-\kappa^2)\sin^2 u$, respectively.
Differentiating in $B_0$ gives $L_1'=-L_2/2$ and $L_3'=L_4/2$, whereas $dq/dB_0=L_2/(2\pi)$. At $B_0=a$ we have $L_1=\pi(1-b)$ and $L_3=0$. Thus \eqref{der} implies
\[
 q=1-L_1/\pi,\qquad S(q)=L_3 .
\]
The rate agrees exactly with Slepian's. This comparison concerns only the exponential scale. It makes no identification of the order-one phase correction.

\subsection{Numerical checks of the rate on three grids}
We use $b=1/2$, $d_i^2=\varphi'(t_i)/n$ and the three maps
\[
 \varphi_1(t)=t,\quad
 \varphi_2(t)=\begin{cases}t,& t\le1/2,\\4t-3/2,& t>1/2,\end{cases}
 \qquad \varphi_3(t)=t+3t^2/2.
\]
Even sizes avoid the corner. The thresholds follow from $q_*=\int_0^1\min(1,b\varphi'(t))\dd t$. The last two grids have regions with $g<b$. To compare with the rate define
\[
 v_n=-\tfrac12(\log\lambda_{nq}+\log\lambda_{nq+1}),\qquad
 \mathfrak d_n=(v_{n+20}-v_n)/20 .
\]
These differences are numerical diagnostics. Theorem~\ref{main} alone does not control finite differences of the remainder.
\begin{center}
\small
\begin{tabular}{cccccrr}
\toprule
Grid & $q_*$ & $q$ & $S_{4096}$ & $S_{16384}$ & $\mathfrak d_{60}$ & $\mathfrak d_{80}$\\
\midrule
1 & $1/2$ & .80 & .791002 & .791004 & \multicolumn{2}{c}{$\mathfrak d_{40}=.790365$}\\
1 & $1/2$ & .90 & 1.198242 & 1.198243 & \multicolumn{2}{c}{$\mathfrak d_{40}=1.197525$}\\
2 & $3/4$ & .80 & .099845 & .099850 & .098791 & .100254\\
2 & $3/4$ & .90 & .419307 & .419309 & .419220 & .418988\\
3 & $11/12$ & .95 & .086978 & .086999 & .084490 & .085559\\
\bottomrule
\end{tabular}
\end{center}
The eigenvalues were computed with 85 decimal digits of working precision. For $S_M$ we take $M$ equal angular cells under $x=x_0+\tan(v/2)$ with $x_0$ the midpoint of $\Delta$. Translation preserves the neutral energy. We integrate each density cap over the cells and use the discrete Fourier multiplier $1/(2|j|)$ on nonzero frequencies, setting the constant mode to zero. In the code the convolution acts on cell masses, so it approximates the potential divided by $M$. Each accelerated projected gradient step subtracts this convolution from the first mass vector and adds it to the second, then projects each vector onto its capped simplex. At a fixed point the two subtracted scalar projection thresholds are $-U(x_*)/M$ and $U(y_*)/M$ in the discrete normalization. We report $-2M$ times their sum after $\lfloor10\sqrt M\rfloor$ steps. The table is a consistency check without certified error bounds.

\part*{II. Relative asymptotics}
\section{The regular four-edge regime}\label{regular}
We keep \eqref{matrix} and \eqref{energy}. In this part $\Delta=[l,r]$, $\varphi$ and $\chi$ are real analytic, $\varphi',\chi>0$ on $[0,1]$, $\psi=\varphi^{-1}$ and
\[
 0<b<\min_\Delta g,\qquad d_i=\chi(t_i)\sqrt{\varphi'(t_i)/n},\qquad
 q_*=b(r-l)<q<1 .
\]
The cell weights in the example of Section 1 satisfy $\widetilde d_i/d_i=1+O(n^{-2})$ uniformly by midpoint Taylor expansion, so every eigenvalue changes by a relative $O(n^{-2})$ by the min--max principle applied to $A_n^{1/2}\operatorname{diag}((\widetilde d_i/d_i)^2)A_n^{1/2}$, which has the same spectrum as the reweighted matrix.

Write $K(x,y)=\sin(\pi B(x-y))/(\pi(x-y))$, $K(x,x)=B$. We use Theorem~\ref{main} and Section 3. Throughout Part II we subtract the exterior free level from the potential. The resulting potential $U$ of $\sigma$ equals $S/2$ on the free part of $\mu$, is at most $S/2$ on $\Delta$ and nonnegative on the line. Densities are also denoted by $\mu,\nu$.

\paragraph{Regularity.}
Write
\[
 A_-<l<x_-<x_+<r<A_+,
\]
\[
 I=[{x_-},{x_+}],\quad L=[{A_-},{x_-}],\quad R=[{x_+},{A_+}].
\]
The first density equals $g$ on $\Delta\setminus I$ and is free in $I^\circ$. The second equals $b$ on $[{A_-},{A_+}]$ and is free on the exterior rays. Free densities lie strictly between their bounds, locally uniformly at finite interior points. At each edge the deficit from the upper bound on the free side is asymptotic to a positive constant times the square root of the distance. We require
\begin{equation*}
 2U<S\quad\text{on }[l,{x_-})\cup({x_+},r].\tag{R}
\end{equation*}
Uniform statements refer to compact families with continuous endpoints and uniformly continuous dependence of $U$ in the sup norm, common analytic neighborhoods and bounds for $\varphi,\psi,\chi$, positive uniform lower bounds for $\varphi',\chi,b,S,g-b$ on their respective domains, the edge coefficients and the displayed separations. The strict interior inequalities persist throughout the family. A single regular mass suffices for the fixed-mass statement.

Set $\Pi(\xi)=(\xi-A_-)(\xi-x_-)(\xi-x_+)(\xi-A_+)$ and define
\[
 \pa=\int_I\frac{\dd x}{\sqrt{\Pi(x)}},\quad
 \pb=\int_R\frac{\dd x}{\sqrt{|\Pi(x)|}},\quad
 \Lambda=2\pi\pb/\pa,
\]
\[
 d\omega_q=\frac{\ind_I\dd x}{\pa\sqrt{\Pi(x)}},\quad
 W=2\int_I\log\chi(\psi(x))\dd\omega_q(x).
\]
\begin{theorem}\label{precise}
Under the above assumptions, uniformly for bounded $\rho=k-1/2-nq$ with integer $k$,
\begin{equation}\label{result}
 \lambda_k(A_n)=\exp\{-nS(q)+W-\Lambda\rho\}\big(1+O(n^{-1})\big).
\end{equation}
In particular taking $q=(k-1/2)/n$ gives $\lambda_k=\exp(-nS(q)+W)(1+O(n^{-1}))$.
\end{theorem}
The absolute index matters since shifting it by one changes the leading term by $e^{-\Lambda}$. The formula also gives $\lambda_{k+1}/\lambda_k=e^{-\Lambda}(1+O(n^{-1}))$ at a fixed mass. No differentiability of the moving edges is used.

\begin{remark}[Uniform grid and critical masses]
For $\varphi(t)=t$, translate the interval by $-1/2$. Proposition~\ref{uniformprop} gives the four edges $A_-=-A_+$ and $x_-=-x_+$ with $x_+=\kappa A_+$. Expanding the arctangents in that proposition gives nonzero square-root coefficients for $0<\kappa<1$. The endpoints depend continuously on mass, so Lemma~\ref{gap} below supplies strictness. Substitution of $x=x_+\sin t$ on the positive half of $I$ and $x^2=A_+^2-(A_+^2-x_+^2)\sin^2t$ on $R$ gives
\[
 \pa=2K(\kappa)/A_+,\qquad \pb=K(\kappa')/A_+,\qquad
 \Lambda=\pi K(\kappa')/K(\kappa),\quad \kappa'=\sqrt{1-\kappa^2}.
\]
This is the derivative in \eqref{der} of the action identified with Slepian's in Section~\ref{uniform}. For $\chi=1$ this yields Theorem~\ref{sharp} independently of Appendix~\ref{relative}. For general grids, an additional contact at an isolated mass can invalidate the sign estimates. The spectral formula at such a mass remains open.
\end{remark}

We combine the discrete meromorphic formulation (compare \cite{Bo}) with steepest descent \cite{DZ,BKMM}. Sections 9--13 construct a solution away from an exceptional lattice. Section 14 works entirely on its complement, including for the count with multiplicities. Thus no estimate of an inverse at a theta zero is required.
\section{Potential inequalities}
In the upper half-plane put
\[
 G(\xi)=-\int(\log(\xi-y)-\log|\ii-y|)\dd\sigma(y)+c
\]
with argument in $(0,\pi)$ and $c$ real chosen so $\Re G_+=U$. Below put $G(\xi)=-\overline{G(\bar\xi)}$. Then
\begin{equation}\label{G}
 G_+-G_-=2U,\quad G_++G_-=-2\pi\ii\sigma((x,\infty)),\quad
 \partial_y\Re G(x+\ii y)=-\pi(P_y*\sigma)(x)
\end{equation}
for $y>0$, with $P_y$ the normalized Poisson kernel. The last equality follows by differentiation. The first two follow by taking boundary values with bounded densities and neutral charge. In particular $\Re G$ above is the Poisson extension of $U$. Indeed the Poisson formula for the subtracted logarithm can be integrated by Fubini since its absolute boundary integral against $(1+x^2)^{-1}$ is bounded uniformly in the source point (use the circle coordinate $u$). Thus $G$ extends through the exterior rays, tends to zero at infinity and is analytic there. For the last assertion use compact support of $U$ in the Schwarz integral and fix the imaginary constant by neutrality in \eqref{G}. This representation also gives local uniform analytic bounds by reflection across intervals of constant real part.

On $({A_-},l)\cup(r,{A_+})$ differentiation of the constant density integral gives
\[
 U''(x)=\int_\Delta\frac{\dd\mu(y)}{(x-y)^2}
 +\int_{\R\setminus[{A_-},{A_+}]}\frac{b-\nu(y)}{(x-y)^2}\dd y>0.
\]
Convexity, nonnegativity and the outer endpoint values give $0<2U<S$ there and $U(l),U(r)>0$. At the physical ends the singular terms of $U'$ are respectively $-g(l)\log|x-l|$ and $g(r)\log|x-r|$ with bounded remainders, by subtracting the endpoint density. Hence $2U<S$ at both ends. On open saturated grid intervals $U=0$ would force the upper normal derivative to be nonnegative, contradicting $-\pi(g-b)<0$.

\begin{lemma}\label{gap}
Condition (R) follows if the four-edge configuration persists for a sequence of smaller masses converging to $q$ with the same grid and bandwidth and converging edges.
\end{lemma}
\begin{proof}
Compare $q_1<q_2=q$ and put $V=U_2-U_1$, $h=(S_2-S_1)/2>0$. If $\max V>h$, then near a maximizing point $U_2>0$ and on the grid $U_1<S_1/2$. Hence $\nu_2=b$ and $\mu_1=g$ there, including the zero extension of $g$. Thus $\sigma_2-\sigma_1\le0$ locally. By \eqref{G} the normal derivative of the extension of $V$ above that point is bounded below by $-Cy$ since the rest of the charge is separated. The drop from the maximum is at most $Cy^2/2$. But the Poisson integral over a fixed distant interval where $V=0$ gives a drop of at least $c_1 y$ for small $y$. This proves $V\le h$. Equality is equally impossible in any common open saturated grid interval, where the charge difference vanishes locally. Each interior saturated point belongs to such an interval for $q_1$ close enough. The physical ends were handled above.
\end{proof}
Appendix~\ref{critical} shows why the four local edge expansions alone do not suffice at an isolated mass.
\section{A meromorphic problem and a trace identity}
Let $z=e^{nS+s}$ with $s$ in a bounded complex set, $D_n(z)=\det(1+zA_n)$ and $\NN=zD_n'/D_n$. Use ordinary transposes and write
\[
 f(\xi)=\binom{e^{\pi\ii B\xi}}{e^{-\pi\ii B\xi}},\quad
 h(\xi)=\frac1{2\pi\ii}\binom{e^{-\pi\ii B\xi}}{-e^{\pi\ii B\xi}},
 \qquad f_i=d_i f(x_i),\quad h_i=d_i h(x_i).
\]
Then $h^Tf=0$, $h^Tf'=B$ and $h_j^Tf_i=(x_i-x_j)(A_n)_{ij}$.
Seek $Y(\infty)=1$ meromorphic with poles only at the nodes, such that
\begin{equation}\label{pole}
 Y Q_i\text{ is regular at }x_i,\qquad
 Q_i=1+\frac{zd_i^2 f(\xi)h(\xi)^T}{\xi-x_i}.
\end{equation}
Here and below $1$ denotes the identity of the indicated size.
\begin{lemma}
The problem is uniquely solvable precisely when $D_n(z)\ne0$, and $\det Y=1$.
\end{lemma}
\begin{proof}
Put $V=(1+zA_n)^{-1}$ when it exists, $F_j=\sum_l V_{jl} f_l$ and
$Y=1-z\sum_j F_j h_j^T/(\xi-x_j)$. Then $F=Yf$ is entire and
$d_i F(x_i)=f_i-z\sum_j(A_n)_{ij}F_j=F_i$. The diagonal term comes from $h^Tf'=B$. Thus the residues cancel in \eqref{pole}. Conversely \eqref{pole} implies that $F$ is entire, and expansion of $(YQ_i)Q_i^{-1}$ gives this residue formula with $F_i=d_iF(x_i)$. Since $\det Q_i=1$, Liouville's theorem gives $\det Y=1$ and uniqueness by division. A nonzero null vector $v$ of $1+zA_n$ would give a nonzero row $-z\sum v_j h_j^T/(\xi-x_j)$ satisfying the homogeneous pole conditions by the same computation. Its product with $Y^{-1}$ would be entire and vanish at infinity.
\end{proof}

Write $\up(v)=1+v \mathsf E_{12}$, $\lo(v)=1+v \mathsf E_{21}$ where $\mathsf E_{ij}$ are the matrix units, $\sg=\diag(1,-1)$, $E=e^{2\pi\ii B\xi}$ and
\[
 M^+=Y\up(E),\qquad M^-=Y\lo(E^{-1}),
\]
\[
 \ell^+=((M^+)^{-1}(M^+)')_{22},\quad \ell^-=((M^-)^{-1}(M^-)')_{11}.
\]
Both formulas extend meromorphically across the line. Put $[v,w]=\det(v,w)$ for columns. Let ${A_-}<c_L<l<r<c_R<{A_+}$. An upper arc $\Gamma^+$ runs from $c_R$ to $c_L$ and a lower arc $\Gamma^-$ returns, forming a positive simple contour.
\begin{lemma}\label{trace}
Whenever $D_n(z)\ne0$,
\begin{equation}\label{traceeq}
 \NN=B(c_R-c_L)+\frac1{2\pi\ii}
 \left(\int_{\Gamma^+} \ell^+\dd\xi+\int_{\Gamma^-}\ell^-\dd\xi+
 \int_{c_L}^{c_R}[F,F']\dd x\right).
\end{equation}
\end{lemma}
\begin{proof}
Let $p(x)_i=d_iK(x,x_i)$, $X=\diag(x_i)$. Expansion of $F(x)=f(x)-z\sum_{i,l}p(x)_i V_{il}f_l$ gives
\[
 [F(x),F(y)]=2\pi\ii(x-y)(K(x,y)-z p(x)^T Vp(y)).
\]
Indeed after division by $2\pi\ii$ the mixed terms have matrix $-z(V(X-y)+(x-X)V)$ between $p(x)^T,p(y)$ and the quadratic term has matrix $z^2 V(XA_n-A_nX)V$. Use $XV-VX=-zV(XA_n-A_nX)V$. Differentiation in $y$ yields
$-d_i^2[F(x_i),F'(x_i)]/(2\pi\ii)=(A_n V)_{ii}$.
The second column of $M^+$ is $E^{1/2}F$ and the first has residue $-zd_i^2 E(x_i)^{-1/2}F(x_i)/(2\pi\ii)$. Thus $\operatorname{res}_{x_i}\ell^+=z(A_nV)_{ii}$. If $M^-=(v,w)$ then $M^+=(v-w/E,Ev)$ and $v=E^{-1/2}F$. Taking column determinants gives
$\ell^+-\ell^-=2\pi\ii B+[F,F']$.
This difference is entire. Integrate $\ell^+$ around the contour and deform the difference on the lower arc to the real segment. Jacobi's formula gives \eqref{traceeq}.
\end{proof}

\section{Removing the poles and choosing the contours}
All jumps are right jumps, with the plus side on the left and the real line oriented to the right. In the domains above and below the grid use $M^\pm$, respectively. Far away use $Y$. Further factors below are applied before a final right multiplication by $e^{-nG\sg}$ in every region. Denote the resulting unknown by $T$. Near the grid set
\[
 u_n=e^{2\pi\ii n\psi},\quad Z=z\chi(\psi)^2,\quad D=1+Z,\qquad
 a=\frac{Zu_n}{1+u_n},\quad c=\frac Z{1+u_n}.
\]
Use a sufficiently thin complex neighborhood with univalent $\psi$, $\Im\psi$ of the sign of $\Im\xi$, and nonvanishing weight. Here $D$ is nonzero for large $n$. The initial jump is
$J_0=(M^-)^{-1}M^+=\left(\begin{smallmatrix}1&E\\-1/E&0\end{smallmatrix}\right)$.
\subsection{The inner interval}
The factors $\lo(a/E)$ above and $\up(cE)$ below remove the poles. The residues of $a,c$ are respectively $zd_i^2/(2\pi\ii)$ and its negative, since $1/\psi'(x_i)=\varphi'(t_i)$. Multiplication gives
\[
 \up(-cE)J_0\lo(a/E)=
 \begin{pmatrix}D&E\\-1/E&0\end{pmatrix}
 =\lo(-1/(DE))D^{\sg}\up(E/D).
\]
Include also $\up(-E/D)$ above and $\lo(-1/(DE))$ below immediately next to $I$. The normalized jump there is $e^{h_n\sg}$ with
\[
 h_n=s+2\log\chi(\psi)+\log(1+1/Z),
\]
the last logarithm small. Remove the additional factor first, then the pole-removing factor as height increases. The upper exponential rates of the two jumps are respectively
\[
 P=2\Re G-2\pi b y-S,\qquad Q=-P-2\pi\Im\psi,\qquad y=\Im\xi>0.
\]
Indeed conjugation multiplies upper entries by $e^{2nG}$ and lower entries by $e^{-2nG}$, and $|u_n|=e^{-2\pi n\Im\psi}$. Both rates vanish on $I$ and have upper normal derivatives $-2\pi\mu,-2\pi(g-\mu)$ by \eqref{G}. These are strictly negative on interior compact sets. Reflection gives the same bounds below even for complex $s$, since the weight-dependent factors and their inverses after extraction of $e^{nS}$ are bounded.

\subsection{The saturated intervals}
The change of pole conditions in a saturated region follows the approach of Baik, Kriecherbauer, McLaughlin and Miller \cite{BKMM}. We give the factors for the sinc kernel explicitly, including the contribution from its diagonal.
Define off the grid
\[
 H=\prod_j(\xi-x_j)\exp\left(-n\int_0^1\log(\xi-\varphi(t))\dd t\right).
\]
Then $H_+/H_-=u_n$ on the grid and one elsewhere. Away from $\Delta$, $H=1+O(n^{-1})$ by the midpoint rule for the logarithm. Integer multiples of $2\pi\ii$ in the exponent do not affect this estimate. With $v=1/a$, $w=1/c$ insert instead the following right factors on the two sides of the saturated grid and a short continuation beyond its ends:
\[
 \mathsf B_+=\begin{pmatrix}H&Ev/H\\0&1/H\end{pmatrix},\qquad
 \mathsf B_-=\begin{pmatrix}1/H&0\\w/(EH)&H\end{pmatrix}.
\]
In the upper half-plane the pole of the first column is killed by $H$. The second column is the regular first column of $M^+\lo(a/E)$ times $Ev/H$, regular since both $v$ and $H$ have simple zeros. Below use the second column of $M^-\up(cE)$ times $w/(EH)$. Zeros of $1+u_n$ beyond the grid are harmless. Before normalization the jump is
\begin{equation}\label{side}
 \mathsf B_-^{-1}J_0 \mathsf B_+=\begin{pmatrix}
 H_-H_+& E(H_-/H_+)(1+v)\\
 -E^{-1}(H_+/H_-)(1+w)&-(v+w+vw)/(H_+H_-)
 \end{pmatrix}.
\end{equation}
Here $v+w+vw=(1+u_n)(1+u_n^{-1})(1+1/Z)/Z$.

For $x=\varphi(t)$ factor out $t-s'$ from $\varphi(t)-\varphi(s')$. The logarithm of the divided difference has uniformly bounded second derivative, so contributes $e^{O(1/n)}$ to $|H|$. The linear product is $\Gamma(nt+1/2)/\Gamma(nt-n+1/2)$ times $n^{-n}$. Integrating $\log|t-s'|$ and using reflection gives
\[
 |H_\pm|=2|\cos(\pi nt)|R_0(nt)R_0(n(1-t)) e^{O(1/n)},\quad
 R_0(v')=\frac{\Gamma(v'+1/2)e^{v'}}{\sqrt{2\pi}(v')^{v'}},\quad 0^0=1.
\]
For $t<0$ the linear factor becomes $R_0(n(1-t))/R_0(-nt)$, and for $t>1$ replace $t$ by $1-t$. Stirling's formula bounds $R_0$ above and away from zero. Thus both $H_-H_+$ and $(1+u_n)(1+u_n^{-1})/(H_-H_+)$ are bounded, including limits at nodes. Normalization makes the diagonal entries of \eqref{side} of orders $e^{-2nU}$ and $e^{-n(S-2U)}$. On the remaining parts of $L,R$ use $J_0$ directly, with normalized diagonal $e^{-2nU},0$.

The side jumps therefore approach
$J(p)=\left(\begin{smallmatrix}0&p\\-1/p&0\end{smallmatrix}\right)$
exponentially away from all four edges. The upper right phase is $E e^{n(G_++G_-)}$, divided by $u_n$ on the grid. It is constant on each side by \eqref{G}, including across $l,r$ since $\psi(l)=0,\psi(r)=1$. Its values satisfy
\begin{equation}\label{phaseratio}
 p_R/p_L=\exp\left(2\pi\ii n\int_{{A_-}}^{{A_+}}(b+\mu-\nu)\dd x\right)=e^{2\pi\ii nq}.
\end{equation}

\subsection{Closing the transformations}
Terminate $\mathsf B_\pm$ at vertical segments through $l_0<l$, $r_0>r$ just outside the grid within the analytic neighborhood. The upper relative matrix is
$\left(\begin{smallmatrix}H&Ev e^{2nG}/H\\0&1/H\end{smallmatrix}\right)$.
Its off-diagonal rate is at most $-Q$ since $|1+1/u_n|\le2e^{2\pi n\Im\psi}$. At height zero this rate is $2U-S<0$. By continuity it stays negative on each entire sufficiently short vertical. The diagonal error is $O(1/n)$ by separation. These bounds hold below and for inverse jumps. The same argument using (R) applies on short fixed-height horizontal boundaries over closed saturated subintervals away from the edges. We keep $M^\pm$ between the saturated and free transformations since their rates $-Q,Q$ have opposite signs.

On the exterior rays $G_+=G_-$ and $Y$ itself needs no jump. The transition from $M^+$ to $Y$ has rate $P+S$, zero on the rays with derivative $-2\pi\nu<0$. The two upper arcs from the exterior edges can be joined above the whole construction: follow the exterior rays at small positive height to $\pm R_1$, then ascend and cross at a large height. Indeed $\Re G=P_y*U\le C y/\operatorname{dist}(x,\supp U)^2$ far to either side and $\Re G\le\|U\|_\infty$ everywhere. The lower construction is reflected. This leaves a bounded contour and the correct normalization at infinity.
\section{The elliptic solution away from the exceptional lattice}
We solve the outer problem with diagonal jump $e^{h_n\sg}$ on $I$ and jumps $J(p_L),J(p_R)$ on $L,R$. Growth of order at most $-1/4$ is allowed at each edge. Let $\rr=\sqrt{\Pi}\sim\xi^2$ cut along $L,R$. Its upper values are $-\ii\sqrt{|\Pi|}$ on $L$, $-\sqrt\Pi$ on $I$ and $\ii\sqrt{|\Pi|}$ on $R$. Integrating $1/\rr=O(\xi^{-2})$ around the cuts gives $\int_L dx/\sqrt{|\Pi|}=\pb$.
Define
\[
 \tau=\ii\pb/\pa,\quad h_*=\int_I h_n\dd\omega_q=s+W+O(e^{-nS}),
 \quad c_*=-\ii\pa h_*/\pb,
\]
\[
 \delta_n=nq+h_*/\Lambda,\quad\delta=nq+(s+W)/\Lambda.
\]
The scalar function
\[
 H_s(\xi)=\frac{\rr(\xi)}{2\pi\ii}\left(
 \int_I\frac{h_n(x)\dd x}{\rr(x)(x-\xi)}
 +\int_L\frac{c_*\dd x}{\rr_+(x)(x-\xi)}\right)
\]
has finite limit at infinity since $-\pa h_*+\ii\pb c_*=0$. Its difference across $I$ is $h_n$ and its sums across $L,R$ are $c_*,0$ by the Cauchy boundary formulas. It is bounded at all ends by subtracting the analytic numerator at each endpoint and integrating the inverse square root. Thus with $C=\diag(p_R^{-1/2},p_R^{1/2})$ the required solution is
\begin{equation}\label{outer}
 P_o=e^{-H_s(\infty)\sg} C^{-1} N_{\delta_n} C e^{H_s\sg},
\end{equation}
where $N_\delta$ is normalized at infinity and has only the jumps $J(e^{-2\pi\ii\delta}),J(1)$ on $L,R$. Indeed $p_L e^{c_*}/p_R=e^{-2\pi\ii\delta_n}$ by \eqref{phaseratio}.

\subsection{Fixing the Abel coordinate}
On the first sheet cut along $[{A_-},{A_+}]$ write
\[
 v(\xi)=\int_{{A_+}}^\xi\frac{\dd x}{2\pa\rr(x)},\qquad
 K_0=(1+\tau)/2.
\]
The upper values at ${A_+},{x_+},{x_-},{A_-}$ are $0,\tau/2,K_0,1/2$. The sums across $R,L$ are respectively zero and one, and $v_+-v_-=\tau$ on $I$. The coordinate on the other sheet is $-v$ modulo the periods $1,\tau$. To check injectivity, the double cover branched at four points has genus one by Riemann--Hurwitz. The cycles over $I,R$ intersect once after a small deformation and give a homology basis with these periods up to orientation. The differential has no zeros, as seen in square-root coordinates and at both infinities. The induced unramified covering of the torus has degree one because the image of its fundamental group contains both generators.

Put
\[
 \beta=\left(\frac{(\xi-{x_-})(\xi-{A_+})}{(\xi-{A_-})(\xi-{x_+})}\right)^{1/4},
 \quad A_0=(\beta+\beta^{-1})/2,\quad B_0=(\beta-\beta^{-1})/(2\ii),
\]
using the product of the normalized fourth roots for the two cuts. Then $\beta_+=\ii\beta_-$ on both cuts. The rows $(A_0,B_0),(-B_0,A_0)$ have jump $J(1)$. On $I^\circ$ the root is positive and $B_0$ has a simple zero at
\[
 x_0=\frac{{A_-}{x_+}-{x_-}{A_+}}{{A_-}+{x_+}-{x_-}-{A_+}}.
\]
Indeed equating the two quadratic polynomials gives a linear equation with a sign change across $I$. Set $v_0=v_+(x_0)$, $v_\infty=v(\infty)$. We claim
\begin{equation}\label{abel}
 v_\infty+v_0=K_0 .
\end{equation}
On the curve $y^2=\Pi(\xi)$ the function
\[
 \frac{(\xi-{x_-})(\xi-{A_+})-y}{(\xi-{x_-})(\xi-{A_+})+y}
\]
has simple zeros at $x_0,\infty$ on the first sheet and simple poles at their partners. Local square-root coordinates give finite nonzero limits at the branch points. By Abel's theorem $2(v_\infty+v_0)$ is a period. Its imaginary part equals $\Im\tau$, and $0<\Re v_0<1/2$, $0<v_\infty<1/2$ by integrating on the exterior through infinity to ${A_-}$. This proves \eqref{abel}.

\subsection{Theta functions and reflection}
Let $\vartheta(v)=\sum_{j\in\mathbb Z} e^{\pi\ii\tau j^2+2\pi\ii jv}$. Its zeros are simple at $K_0+\mathbb Z+\tau\mathbb Z$ by the Jacobi triple product. Define
\[
 f_D(v)=e^{2\pi\ii\delta v}\frac{\vartheta(v+D+\delta\tau)}{\vartheta(v+D)},
 \qquad \eta_1=K_0+v_0,\quad \eta_2=K_0-v_0 .
\]
Translation by $1$ multiplies this function by $e^{2\pi\ii\delta}$ and translation by $\tau$ preserves it. Consequently
\[
 N_*=\begin{pmatrix}
 A_0 f_{\eta_1}(v)& B_0 f_{\eta_1}(-v)\\
 -B_0 f_{\eta_2}(v)& A_0 f_{\eta_2}(-v)
 \end{pmatrix}
\]
has the required jumps. For example on $L$ use $v_+=1-v_-$ in the second column to get the first lower column times $e^{-2\pi\ii\delta}$. The possible pole in row one requires argument $-v_0$ modulo periods, hence on the first sheet occurs only in column two at $x_0$. The factor $B_0$ cancels it. In row two the possible pole in column one cancels in the same way. No denominator vanishes at a branch point. Since $B_0(\infty)=0$,
\[
 N_\delta=\diag(f_{\eta_1}(v_\infty)^{-1}, f_{\eta_2}(-v_\infty)^{-1}) N_* .
\]
By \eqref{abel} the two theta arguments before translation at infinity are $2K_0,0$. Thus this formula works whenever
\begin{equation}\label{excluded}
 \delta\notin \tfrac12+\mathbb Z+\frac{\pi\ii}{\Lambda}(2\mathbb Z+1).
\end{equation}
The determinant has removable singularities by the $O(|\xi-e|^{-1/2})$ bound at each edge $e$ and equals one. Division proves uniqueness by the same bound. In particular, with $J=J(1)$,
\begin{equation}\label{sym}
 N_{\delta+1}=N_\delta,\qquad N_{-\delta}=J^{-1}N_\delta J
\end{equation}
since conjugation inverts the phase parameter. Hence all bounds on compact contours away from the edges, including derivatives on either continued bank, are uniform for bounded imaginary parts at fixed positive distance from the excluded set. Reduce the real part modulo one and apply compactness to the explicit formula with the removable poles filled in. The same applies to $\delta_n$ for large $n$, and replacing $N_{\delta_n}$ by $N_\delta$ there costs $O(e^{-nS})$.

\section{Four edge solutions}
\subsection{Exact sectors in each disk}
The following formulas specify transformations by right factors and therefore make sense before solvability of \eqref{pole} is known. Near either inner edge use the free matrices before normalization
\[
 F_+=M^+\lo(a/E)\up(-E/D),\qquad F_-=M^-\up(cE)\lo(-1/(DE))
\]
in the sectors adjacent to $I$. In the sectors adjacent to the side interval use
$C_+=F_+\lo(-Du_n/E)$ and $C_-=F_-\up(-DE/u_n)$. Direct products give
\[
 C_-^{-1}C_+=\begin{pmatrix}0&E/u_n\\-u_n/E&1/D\end{pmatrix},\qquad
 (M^+)^{-1}C_+=
 \begin{pmatrix}1+u_n&-E/D\\-u_n/E&(1+Z/(1+u_n))/D\end{pmatrix}.
\]
After $e^{-nG\sg}$ multiply temporarily by $e^{\mp h_n\sg/2}$ in the upper and lower halves, respectively. This removes the free jump. The side jump and the two transitions from free to side sectors, upper first, are exactly
\begin{equation}\label{inner}
 \begin{pmatrix}0&p\\-1/p&e^{-n\Phi}\end{pmatrix},\qquad
 \lo(-p^{-1}e^{n\Phi}),\qquad \up(-p e^{n\Phi}),
\end{equation}
where $p$ is the phase on that side and $\Phi=S-2U$ on the side. Indeed $p^{-1}e^{n\Phi}=e^{nS}u_n E^{-1}e^{-2nG}$ above and
$p e^{n\Phi}=e^{nS}E u_n^{-1}e^{2nG}$ below. These identities define the same analytic phase through the side, taking the logarithm after subtraction of the constant imaginary value at the edge.

At the outer edges the free matrix is $Y$ and the side matrices are $M^\pm$. After normalization the corresponding three jumps are
\[
 \begin{pmatrix}e^{-n\Phi}&p\\-1/p&0\end{pmatrix},\qquad
 \up(p e^{n\Phi}),\qquad\lo(p^{-1}e^{n\Phi}),
\]
where $\Phi=2U$ on the side, $p e^{n\Phi}=E e^{2nG}$ above and $p^{-1} e^{n\Phi}=E^{-1} e^{-2nG}$ below.

Use a local coordinate $w$ positive toward the side interval. For a deficit coefficient $\gamma>0$ one has
\begin{equation}\label{phi}
 \Phi(w)=\tfrac{4\pi}{3}\gamma w^{3/2}(1+O(w)),\qquad |\arg w|<\pi ,
\end{equation}
with a convergent series in parentheses and real coefficients. In fact $p_0=\Re\Phi$ above the original axis is $Q$ at an inner edge and $P+S$ at an outer one. It vanishes on the free bank, has zero normal derivative on the side, and has upward derivative $-2\pi(g-\mu)$ or $-2\pi(b-\nu)$ on the respective free banks. For this real argument reflect horizontally if needed to keep the upper half-plane uppermost. Under $w=\zeta_0^2$ extend evenly across the real axis and oddly across the imaginary axis. The open side traces are smooth by subtracting the local analytic density in the Cauchy integral. Boundedness removes the origin. Only $\Re\zeta_0^{2j+1}$ occur, and the first term is absent since the free derivative is bounded. As $\partial_y\Re(-t+\ii y)^{3/2}|_{0+}=-3\sqrt t/2$, the coefficient follows. The imaginary constant is fixed by vanishing at the edge. Uniform harmonic bounds on the reflected disk and the lower bound on $\gamma$ allow a common radius.

Right multiplication by $J$ conjugates jumps by $J^{-1}(\cdot)J$ and changes outer type to inner type with $p$ replaced by $1/p$. Reversing coordinates interchanges banks and inverts the real jump. A further multiplication by $J$ then restores inner type with the current parameter replaced by $-1/p$, as follows by inverting the first matrix in \eqref{inner} and exchanging the ray transitions. The factors are listed in order:
\[
\begin{array}{ccccc}
\text{edge}&w&\text{initial}&\text{after reversal}&p_f\\ \hline
 {A_-}&\xi-{A_-}&J&1&1/p_L\\
 {x_-}&{x_-}-\xi&1&J&-1/p_L\\
 {x_+}&\xi-{x_+}&1&1&p_R\\
 {A_+}&{A_+}-\xi&J&J&-p_R
\end{array}
\]
Finally multiply by $\diag(\sqrt{p_f},1/\sqrt{p_f})$. Let $K_\pm$ denote the total temporary multiplier, including the inner scalar correction when present. The conformal coordinate
$\zeta=n^{2/3}(3\Phi/4)^{2/3}$ has positive derivative in $w$ at zero. The two rays are the inverse images of $\arg\zeta=\pm2\pi/3$.

\subsection{Airy matrix}
Write $\omega=e^{2\pi\ii/3}$, $v_j=(\Ai(\omega^j\zeta),\omega^j\Ai'(\omega^j\zeta))^T$. By \cite[9.2.12]{DLMF}, $v_0+\omega v_1+\omega^2v_2=0$. Define
\[
\begin{array}{c|c}
 \arg\zeta& V_{\rm Ai}\\ \hline
 (0,2\pi/3)&(v_0,\omega^2 v_2)\\
 (2\pi/3,\pi)&(-\omega v_1,\omega^2 v_2)\\
 (-2\pi/3,0)&(v_0,-\omega v_1)\\
 (-\pi,-2\pi/3)&(-\omega^2 v_2,-\omega v_1)
\end{array}
\qquad
 \mathsf D_+=1,\quad \mathsf D_-=J^{-1}
\]
with signs now taken in the $\zeta$ plane. Put
$\mathcal Y=V_{\rm Ai}e^{(2/3)\zeta^{3/2}\sg}\mathsf D_\pm$.
Before the final $\mathsf D_\pm$, the positive and negative real jumps are $\up(-e^{-n\Phi}),-J$ and the free-to-side transitions above and below are $\lo(-e^{n\Phi}),\lo(e^{n\Phi})$ by the column identity. Including $\mathsf D_\pm$ gives \eqref{inner} with $p=1$ and no negative-axis jump. The Wronskians are constant and nonzero by the leading asymptotics, so the solution and inverse are bounded at zero.

The Airy expansions \cite[9.7.5--6]{DLMF} give
\[
 \mathcal Y=\mathcal Y_0(1+O(|\zeta|^{-3/2})),\qquad
 \mathcal Y_0=\frac{\zeta^{-\sg/4}}{2\sqrt\pi}
 \begin{pmatrix}1&-\ii\\-1&-\ii\end{pmatrix}\mathsf D_\pm .
\]
Each rotated argument has absolute argument at most $2\pi/3$, so the estimate holds on both banks of every ray. Only the positive jump $J$ remains for $\mathcal Y_0$. Set
\[
 P_{\rm loc}=(P_o K_\pm\mathcal Y_0^{-1})\mathcal Y K_\pm^{-1}.
\]
The parenthesis has no jump and is $O_n(|w|^{-1/2})$, hence extends analytically through zero. The determinants of $\mathcal Y_0,\mathcal Y$ coincide by their constant Wronskians and asymptotics. Thus $P_{\rm loc}$ has unit determinant and solves the exact jumps in the disk. On its boundary $P_{\rm loc}P_o^{-1}=1+O(n^{-1})$ in matching bases since $|\zeta|\asymp n^{2/3}$. We next account for the changes of basis.
\section{Matching and solvability}
\begin{proposition}\label{solv}
For bounded complex $s$ and $\delta$ a fixed positive distance from the excluded lattice in \eqref{excluded}, $D_n(e^{nS+s})\ne0$ for all sufficiently large $n$. Off the disks and contours, $T=(1+O(n^{-1}))P_o$ locally uniformly, also after one spatial derivative of the error.
\end{proposition}
\begin{proof}
We first verify the changes between exact local and exterior transformations. At an inner edge the upper side comparison, before normalization, is
\begin{equation}\label{compare}
 \mathsf B_+^{-1}(M^+)^{-1}C_+=
 \begin{pmatrix}
 (1+1/Z)(1+u_n)/H & -E(1+u_n)/(Zu_nH)\\
 -Hu_n/E&H(1+Z/(1+u_n))/D
 \end{pmatrix}.
\end{equation}
In the closed upper half of the disk $H/(1+u_n)=1+O(n^{-1})$, with removable values filled in. To see this, use the analytic logarithm of the divided difference in Section 10 for complex $t=\psi(\xi)$, still with a bounded second derivative in the integration variable. For the linear part the upper ratio equals $R_0(nt)R_0(n(1-t))$. Indeed on the real line the product sign is $(-1)^{\#\{j:t_j>t\}}$ and the integral phase is $e^{-n\pi\ii(1-t)}$, producing precisely the phase of $1+u_n$. Continue the gamma formula from an open real subinterval by reflection and analyticity. Both gamma arguments stay in Stirling sectors with real parts comparable to $n$. Below the corresponding denominator is $1+u_n^{-1}$.

On each half-circle let $\vartheta_0=|\arg\zeta|$, measured from the side. Arrange the exterior saturated boundary at $\pi/6$ and the two inner free boundaries at $3\pi/4$ (pole removal) and $5\pi/6$ (additional factor). We give the estimates after normalization.
\begin{enumerate}
\item For $0\le\vartheta_0\le\pi/6$ the diagonal entries in \eqref{compare} are $1+O(1/n)$ by the ratio estimate. The upper right rate is $-\Re\Phi$, strictly negative. The lower left rate is bounded above by $-2\Re G-2\pi\Im\psi+2\pi by$, negative on a sufficiently small disk since its value at the edge is $-S$.
\item From $\pi/6$ to $2\pi/3$ the exterior basis is $M^+$. In $(M^+)^{-1}C_+$ the diagonal corrections are exponentially small because $\Im\psi$ is separated from zero there. The upper right rate is $P=-\Re\Phi-2\pi\Im\psi$. The negative term linear in the radius dominates the term of order radius to the power $3/2$. The lower left rate has the preceding negative bound.
\item From $2\pi/3$ to $5\pi/6$ the interior uses $F_+$. Both $Q=\Re\Phi$ and $P$ are strictly negative, so comparison with either exterior free transformation or $M^+$ costs exponentially little. Closer to the free real bank the bases coincide.
\end{enumerate}
For the lower half-circle the analogue of \eqref{compare} is
\[
 \mathsf B_-^{-1}(M^-)^{-1}C_-=
 \begin{pmatrix}
 H(1+Z/(1+u_n^{-1}))/D&-HE/u_n\\
 -(1+u_n)/(ZEH)& (1+1/Z)(1+u_n^{-1})/H
 \end{pmatrix}.
\]
In particular the apparent pole in the lower left entry is removable by the estimate for $H/(1+u_n^{-1})$ and the remaining factor $u_n$ is retained in the phase. The lower formulas follow by conjugating the right factors by the column exchange matrix and replacing $u_n,E,G$ by $u_n^{-1},E^{-1},-G$, keeping $Z$ unchanged. Their modulus bounds are identical. For an outer disk continue the boundary between $M^\pm$ and $Y$ directly from the ray $2\pi/3$, where $\Re\Phi<0$. There is no additional basis mismatch.

For clarity, the connections to the fixed-height pieces can be made in the local sectors of \eqref{phi} on a slightly larger disk. On the saturated side stay between angles zero and $\pi/6$ for the inner side comparison. On the free side go toward $\pi$ from the indicated angles, preserving the order of the two boundaries. Here $\Re\Phi<0$ up to the free axis in the open sector beyond $2\pi/3$. The real part of the remainder is bounded by $C|w|^{5/2}(\pi-|\arg w|)$ near that axis by the real power series, so the negative linear term in $P$ still dominates. One can thus join to arbitrarily small positive heights over interior compact sets. The outer free sectors use the same negative sign. Take fixed positive heights after these choices. All pieces may be chosen piecewise smooth with distinct outgoing tangents at junctions, uniformly under small changes in the data. The strict margins, reflection bounds and compactness give a finite cover for uniform estimates.

To apply the small-norm argument of \cite{DZ,DKMVZ}, let $\mathcal P$ be $P_o$ outside and $P_{\rm loc}$ inside the disks, in the original normalized bases. For $T=\mathcal R\mathcal P$ prescribe the jump
\[
 1+\Delta_n=\mathcal P_- J_{\rm exact}\mathcal P_+^{-1}
\]
on the remaining finite network $\Sigma$, including the changes of basis on the circles. There are no error jumps inside the disks. By the preceding estimates, the boundary matching and Sections 10--11,
$\|\Delta_n\|_\infty+\|\Delta_n\|_2=O(n^{-1})$.
More explicitly, orient a circle so the interior is on the plus side. Write $V_c$ for its exact change of normalized basis. Then
\[
 P_o V_c P_{\rm loc}^{-1}-1
 = P_o(V_c-1)P_{\rm loc}^{-1}+(P_oP_{\rm loc}^{-1}-1).
\]
The first term is $O(n^{-1})$ by the three arc estimates and boundedness of the two matrices on the circle. The second has the same bound by Airy matching. On open real segments the exact side error is conjugated by bounded outer banks, and on the other arcs it is the normalized triangular or vertical error that is conjugated. The total length is uniformly bounded. This gives the two norm estimates without a pointwise assertion at the junctions.

In particular neither the verticals nor the circle comparisons require exponential accuracy for their diagonal entries.

Let $\mathcal C$ be the Cauchy integral with kernel $1/(2\pi\ii(t-\xi))$ on $\Sigma$. Its minus trace $\mathcal C_-$ is uniformly bounded on $L^2$. On a smooth piece parametrized by arc length the singular kernel differs from the straight Hilbert kernel by a bounded kernel for $C^2$ pieces. Between incident pieces the bound is $C/(s'+t')$ in distances from the vertex, bounded on $L^2$ by Schur's test with weight $(s')^{-1/2}$. The Schur integral used here is $\int_0^\infty (s'+t')^{-1}(t')^{-1/2}\dd t'=\pi(s')^{-1/2}$. Separated pieces give bounded kernels. Consequently the operator $f\mapsto\mathcal C_-(f\Delta_n)$ has norm at most $C\|\Delta_n\|_\infty<1/2$ for all sufficiently large $n$, uniformly off the specified lattice neighborhoods. Thus
\[
 m=1+\mathcal C_-(m\Delta_n),\qquad
 \mathcal R=1+\mathcal C(m\Delta_n)
\]
are solved by a Neumann series with $\|m-1\|_2=O(n^{-1})$. Indeed $\|m-1\|_2\le 2\|\mathcal C_-\|\|\Delta_n\|_2$ and $\|m\Delta_n\|_2=O(n^{-1})$. The boundary value formula gives $\mathcal R_-=m$ and $\mathcal R_+=m+m\Delta_n$, as required. Cauchy--Schwarz and the arc length bound in balls give
\begin{equation}\label{error}
 |\mathcal R(\xi)-1|\le\frac{C}{n\sqrt{\operatorname{dist}(\xi,\Sigma)}} .
\end{equation}
Indeed summing over dyadic annuli starting at the distance bounds the integral of $|t-\xi|^{-2}$ by a constant times the reciprocal distance.

We justify inversion of the transformations to avoid assuming the very solvability being proved. In a sector let $\mathfrak B$ be the full right factor from $Y$ to $T$. Define $Y=\mathcal R\mathcal P\mathfrak B^{-1}$. On open arcs its traces agree by construction. The analytic pieces glue, for example by integrating against a smooth test function on the two sides and passing to the locally $L^2$ Cauchy traces. At a node use $YQ_i$ instead. In each incident sector $Q_i^{-1}\mathfrak B$ and its inverse are bounded for fixed $n$: apply the pole cancellations of Sections 10 and 12 to the local trial solution $Q_i^{-1}$ and use determinant one. This also treats an edge coincident with a node. At $l,r$ the log integrals have finite one-sided limits and the product has no zero there. At disk centers $P_{\rm loc}$ is bounded for fixed $n$. At all remaining junctions the other factors are bounded sectorwise. On a circle of small radius $h$ about any such point the integral of the norm is $O_n(\sqrt h)$ by \eqref{error}, since the outgoing smooth arcs cross the circle transversely and the inverse square-root angular singularities are integrable. All negative Laurent coefficients therefore vanish. This proves \eqref{pole} with the required normalization. The first lemma of Section 9 and Cauchy's estimates now give the assertion.
\end{proof}

\section{Absolute index and location of the zero}
\subsection{The two trace arcs}
Choose ${A_-}<c_L'<c_L<l_0<l<r<r_0<c_R<c_R'<{A_+}$.
On $[c_L',c_R']$ the potential is bounded below by a positive constant. For a small fixed height $h$ we have
\[
 \Re G(x+\ii y)-\pi by\ge\eps>0,\qquad 0\le y\le h
\]
using the upper bank. Take rectangular upper and lower arcs in Lemma~\ref{trace} of height $h/2$, and a larger rectangle through the primed abscissae of height $h$ above and below. Choose these first, then make the inner disks and pole-removing regions small enough to be inside the smaller rectangle. Keep the outer disks away and close the outer transitions above and below both rectangles. Thus on the upper arcs $T=M^+e^{-nG\sg}$, and on the lower arcs $T=M^-e^{-nG\sg}$.

The estimate $\mathcal R=1+O(n^{-1})$ with derivative holds to the endpoints of these arcs on each bank. In a small disk about each crossing only the side jump remains. The exact side jump differs from $J(p)$ by $e^{-2nU}\mathsf E_{11}$. The two branches of $G$ continue analytically here since the charge density is constant $-b$. The real part of their difference remains positive on a smaller disk. Thus the error jump extends there as $1+O(e^{-cn})$ using the analytic continuations of $P_o$ from each bank. Extend the upper error through the segment by multiplying the lower error by this extended jump. On a smaller fixed circle the integral of its difference from one in norm is $O(1/n)$ by \eqref{error} at the two crossings. Cauchy's formula gives the bound with derivative still further inside. The lower extension uses the inverse jump.

On the larger rectangle the entire vector $F$ is $E^{-1/2}e^{-nG}T_{\cdot 2}$ above and $E^{1/2}e^{nG}T_{\cdot 1}$ below. Both are $O(e^{-\eps n})$. By the maximum principle and interior derivative bound the same holds for $F,F'$ along $[c_L,c_R]$. This proves exponential smallness of the last integral in \eqref{traceeq} without estimating individual residues.

\subsection{A reflection formula for the trace}
For $\delta$ satisfying \eqref{excluded} define
\[
 \mathcal T(\delta)=\frac1{2\pi\ii}\left(
 \int_{\Gamma^+}(N_\delta^{-1} N_\delta')_{22}\dd\xi+
 \int_{\Gamma^-}(N_\delta^{-1} N_\delta')_{11}\dd\xi\right).
\]
Here primes inside integrals denote spatial derivatives. By \eqref{sym} and determinant one,
\begin{equation}\label{odd}
 \mathcal T(\delta+1)=\mathcal T(\delta),\qquad
 \mathcal T(-\delta)=-\mathcal T(\delta).
\end{equation}
Indeed $J$ interchanges the diagonal entries under conjugation, and their sum is zero. Along the trace arcs, \eqref{outer} and the error estimates yield
\[
 \begin{aligned}
 \ell^+&=-nG'-H_s'+(N_\delta^{-1}N_\delta')_{22}+O(n^{-1}),\\
 \ell^-&=\phantom{-}nG'+H_s'+(N_\delta^{-1}N_\delta')_{11}+O(n^{-1}).
 \end{aligned}
\]
Right diagonal conjugations do not alter diagonal entries. Replacement of $\delta_n$ by $\delta$ is valid also for the spatial derivatives. The integrals of the $G$ terms sum to
\[
 n[(G_++G_-)(c_R)-(G_++G_-)(c_L)]
 =2\pi\ii n(q-b(c_R-c_L))
\]
by \eqref{G}. The scalar terms sum to $-c_*$ by the two side sums of $H_s$. Substituting into \eqref{traceeq} cancels the width term and gives
\begin{equation}\label{traceexp}
 \NN(e^{nS+s})=\delta+\mathcal T(\delta)+O(n^{-1}).
\end{equation}
No assertion is needed about the behavior of $\mathcal T$ at a removed point.

\subsection{Two counts and a first moment}
\begin{proof}[Proof of Theorem~\ref{precise}]
Write $z_0=\exp(nS-W+\Lambda\rho)>0$, $z=z_0e^t$ and
$\mathfrak L(t)=\partial_t\log D_n(z_0e^t)=\NN(z_0e^t)$ as a logarithmic derivative. Then $\delta=k-1/2+t/\Lambda$. The forbidden set in the $t$ plane is
$\Lambda\mathbb Z+(2\mathbb Z+1)\pi\ii$.
For $j=0,\pm1$, uniformly at bounded $t$ separated from this set, \eqref{traceexp} and \eqref{odd} imply
\begin{equation}\label{paired}
 \mathfrak L(t)+\mathfrak L(j\Lambda-t)=2k-1+j+O(n^{-1}).
\end{equation}
The two $\delta$ values sum to an integer. Proposition~\ref{solv} ensures that the determinant is nonzero at both arguments.

For $j=\pm1$ the number of zeros of $D_n$ in $|z|<z_0e^{j\Lambda/2}$ counted with multiplicities is
\[
 \frac1{2\pi}\int_{-\pi}^{\pi}\mathfrak L(j\Lambda/2+\ii y)\dd y
 = k+\frac{j-1}{2}+O(n^{-1}),
\]
by pairing $y,-y$ in \eqref{paired}. Both contours stay uniformly separated from the forbidden set. Integrality makes the two counts exactly $k-1,k$ for large $n$. Thus the unique intervening zero is simple and equals $-1/\lambda_k$, since the zeros are negative real and their moduli are the ordered reciprocals.

Consider the positively oriented rectangle boundary $\mathcal C$ with vertices $\pm\Lambda/2\pm\pi\ii$ in the $v$ plane. The function $D_n(z_0e^{\ii\pi+v})$ has just one zero inside, at $v_0'=\log(1/(z_0\lambda_k))$. Its horizontal sides correspond to positive arguments and the vertical sides to the two counting circles. On the entire boundary \eqref{paired} with $j=0$ and exact $2\pi\ii$ periodicity give
\[
 \mathfrak L(\ii\pi+v)+\mathfrak L(\ii\pi-v)=2k-1+O(n^{-1}).
\]
The residue theorem gives $v_0'=(2\pi\ii)^{-1}\int_{\mathcal C}v \mathfrak L(\ii\pi+v)\dd v$. Changing $v$ to $-v$ preserves the orientation and the product $v\dd v$. Adding the two representations eliminates the constant by $\int_{\mathcal C}v\dd v=0$. The perimeter and $|v|$ are bounded, so $2v_0'=O(n^{-1})$. Exponentiating proves \eqref{result}.
\end{proof}

\begin{corollary}\label{period}
On an open interval of masses satisfying the compact regularity assumptions locally for fixed $\varphi,b,\chi$, we have $S'(q)=\Lambda(q)$.
\end{corollary}
\begin{proof}
Fix $q$ and let $h\to0$ through nonzero real values. Put $n=\lfloor1/|h|\rfloor$ and take $k$ nearest to $nq+1/2$. Use \eqref{result} twice for the very same matrix and index at masses $q$ and $q+h$. Both offsets are bounded. The functions $\Lambda,W$ are continuous by the affine substitution on each moving interval removing the integrable square-root singularities, followed by dominated convergence. Subtracting the logarithms gives
\[
 n(S(q+h)-S(q))=nh\Lambda(q+h)+W(q+h)-W(q)
 +\rho(\Lambda(q)-\Lambda(q+h))+O(n^{-1}).
\]
Since $n|h|\to1$, the difference quotient tends to $\Lambda(q)$ from either side.
\end{proof}
\section{An analytic nonuniform example}
Here the equilibrium can be checked without a numerical free-boundary solver. Put
\[
 {\mathfrak a}=\tfrac12,\quad {\mathfrak h}=\tfrac32,\quad \gamma_0 =\tfrac12,\quad f(y)=1+\gamma_0 y,\quad
 Z_0=2(1+\gamma_0 /3),
\]
\[
 \psi(x)=\tfrac12+(x+\gamma_0 x^3/3)/Z_0\quad(-1\le x\le1).
\]
Use edges $-\sqrt {\mathfrak h},-\sqrt {\mathfrak a},\sqrt {\mathfrak a},\sqrt {\mathfrak h}$. Write
\[
 d\eta(v)=\frac{\ind_{({\mathfrak a},{\mathfrak h})}\dd v}{\pi\sqrt{(v-{\mathfrak a})({\mathfrak h}-v)}},\qquad
 b_0=\int_{\mathfrak a}^1 f\dd\eta=\frac{1+\gamma_0 }2-\frac{\gamma_0 (1-{\mathfrak a})}\pi,\quad b=b_0/Z_0 .
\]
In particular $b_0<1$. For $y\notin[{\mathfrak a},{\mathfrak h}]$ put
\[
 M(y)=\sqrt{|(y-{\mathfrak a})(y-{\mathfrak h})|}\int_{\mathfrak a}^1\frac{f(v)}{|y-v|}\dd\eta(v).
\]
Use unnormalized densities $\mu_0=M(x^2)$ for $x^2<{\mathfrak a}$, $f(x^2)$ for ${\mathfrak a}\le x^2\le1$ and zero elsewhere, and $\nu_0=b_0$ for $x^2\le {\mathfrak h}$, $b_0-M(x^2)$ otherwise. Divide both by $Z_0$.

To verify the constraints, the arcsine integral over the whole interval with numerator one is $1/\sqrt{|(y-{\mathfrak a})(y-{\mathfrak h})|}$ by $v=1-(1-{\mathfrak a})\cos t$. For $0\le y<{\mathfrak a}$ this gives
\[
 \frac{f(y)-M(y)}{\sqrt{({\mathfrak a}-y)({\mathfrak h}-y)}}=
 f(y)\int_1^{\mathfrak h}\frac{\dd\eta(v)}{v-y}-\frac{\gamma_0}{2}
 \ \ge\ \frac1{2({\mathfrak h}-y)}-\frac{\gamma_0}{2}>0 .
\]
For $y>{\mathfrak h}$, $0<M(y)<b_0$ because $\sqrt{(y-{\mathfrak a})(y-{\mathfrak h})}<y-1$. Both deficits have strictly positive square-root coefficients at the corresponding edges and $\nu_0=O(x^{-2})$ at infinity by expansion.

For completeness define in the upper half-plane
\[
 T_0(z)=\pi\sqrt{z^2-{\mathfrak a}}\sqrt{{\mathfrak h}-z^2}
 \int_{\mathfrak a}^{\mathfrak h}\frac{f(v)\ind_{v<1}-b_0}{z^2-v}\dd\eta(v).
\]
The first root behaves as $z$ off the central cut, the second is positive at zero with cuts on the exterior rays. Extend below by conjugation. On the positive line the product of roots has phases $\ii,1,-\ii$ in order. The Cauchy boundary formula gives $-\Im T_{0,+}/\pi=\mu_0-\nu_0$ and $\Re T_{0,+}=0$ on the free intervals. The real part is odd and the imaginary part even. The leading integral at infinity vanishes by the choice of $b_0$, so $T_0=O(z^{-2})$. It is bounded at the edges by subtracting the local numerator and has only logarithmic singularities at $\pm1$. Integrating around the line therefore gives $T_0(z)=\int(\mu_0-\nu_0)(x)\dd x/(z-x)$. Taking $z$ to imaginary infinity after multiplication by $z$ gives equality of the masses.

The unnormalized logarithmic potential tends to zero at infinity by neutrality and the quadratic tail. Its derivative is $-\Re T_{0,+}$. For $\sqrt {\mathfrak a}<x<\sqrt {\mathfrak h}$, $y=x^2\ne1$, put $\mathfrak d(y)=\sqrt{(y-{\mathfrak a})({\mathfrak h}-y)}$. Then
\[
 \Re T_{0,+}(x)=f(y)\log\frac{1-{\mathfrak a}+\mathfrak d(y)}{|1-y|}-\frac{\pi \gamma_0 }2\mathfrak d(y)=:p(x).
\]
Indeed the constant arcsine principal value on the full interval vanishes. Split $f(v)=f(y)+\gamma_0 (v-y)$ and substitute $t'=\tan(t/2)$ above. The remaining principal value times $\mathfrak d(y)$ is $2\mathfrak d(y)\int_0^1 dt'/((y-{\mathfrak a})-({\mathfrak h}-y)t'^2)$, giving the logarithm. It equals $\arctanh(\mathfrak d(y)/(1-{\mathfrak a}))$, so $p(x)>0$. This proves (R) and the other potential inequalities. They suffice for minimality: for any admissible variation at the same mass, integrate $U-S/2$ against the change in $\mu$ and $-U$ against the change in $\nu$. Both integrals are nonnegative by saturation, and the quadratic remainder is nonnegative by positivity of logarithmic energy for neutral charges on the circle (equivalently its Fourier series). Here $S/2$ initially denotes the candidate inner level. Allowing a trial mass $q'$ in the same comparison gives $\F(q')\ge\F(q)+S(q'-q)$, where $S$ on the right is the candidate scalar. Differentiability identifies it with $\F'(q)$.

Consequently the parameters for $\chi(\psi(x))=\exp(w x^2)$ are
\[
 q=1-\frac2{Z_0}\int_0^{\sqrt {\mathfrak a}}(f(x^2)-M(x^2))\dd x,\qquad
 S=\frac2{Z_0}\int_{\sqrt {\mathfrak a}}^{\sqrt {\mathfrak h}}p(x)\dd x .
\]
The substitution above gives
\[
f(y)-M(y)=(2/\pi)f(y)\arctan\sqrt{({\mathfrak a}-y)/({\mathfrak h}-y)}-\gamma_0 \sqrt{({\mathfrak a}-y)({\mathfrak h}-y)}/2\quad (0\le y<{\mathfrak a}).
\]
With complete elliptic integrals in the modulus convention of Section~\ref{uniform}, $\kappa=\sqrt{{\mathfrak a}/{\mathfrak h}}$, $\kappa^\prime=\sqrt{1-\kappa^2}$,
\[
 \Lambda=\pi K(\kappa^\prime)/K(\kappa),\qquad W=2w\mathfrak h(1-E(\kappa)/K(\kappa)).
\]
Here $K,E$ denote the complete integrals of the first and second kinds. To obtain these formulas use $x=\sqrt {\mathfrak a}\sin t$ on the positive half of $I$ and $x^2={\mathfrak h}-({\mathfrak h}-{\mathfrak a})\sin^2 t$ on $R$. Here $q=0.9176066453\ldots$, $b=0.2873239408\ldots$, $S=0.8838781572\ldots$, $\Lambda=3.6761641033\ldots$ and $W=0.5252875106\ldots\,w$.

For the nearest integer $k$ to $nq+1/2$ the table gives $\log(z_0\lambda_k)$ with $z_0$ as in Section 14. The last two columns count zeros inside the smaller and larger circles for both weights.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$n$&$k$&$w=0$&$w=1$&smaller&larger\\\midrule
20&19&$-0.011291$&$-0.062549$&18&19\\
40&37&$-0.004650$&$-0.005230$&36&37\\
80&74&$ 0.000638$&$-0.012537$&73&74\\
120&111&$-0.004728$&$-0.022058$&110&111\\
160&147&$-0.002461$&$-0.000441$&146&147\\
240&221&$-0.001038$&$-0.008082$&220&221\\
320&294&$-0.000023$&$-0.000958$&293&294\\
480&441&$0.000143$&$-0.001779$&440&441\\
\bottomrule
\end{tabular}
\end{center}
The offset $\rho$ varies with $n$. The errors need not decrease at every step. Through $n=120$, direct symmetric diagonalization at 100 and 140 decimal digits agreed to the precision shown. For the larger sizes reflection symmetry splits $A_n$ into two blocks of half the size with entries $(A_n)_{ij}\pm(A_n)_{i,n-1-j}$ for $i,j<n/2$. For a trial $\lambda=z_0^{-1}e^u$ we count positive pivots of both shifted blocks by symmetric elimination. At $u=-0.04,0.04$ the totals are $k,k-1$. We also check the wider counting thresholds $u=\pm\Lambda/2$. For the intervening root use the secant method on $\det(A_n-\lambda I)/\lambda^{n-k}$. Matrix arithmetic uses 300 decimal digits and midpoint rounding, with the equilibrium parameters computed separately at 100 digits. These are numerical checks without certified error bounds.

\paragraph{A test independent of the rate.}
Write $\lambda_k(n)$ for the eigenvalue at size $n$ and put
\[
 C_n=\left(\frac{\lambda_k(n)^3}{\lambda_{3k-1}(3n)}\right)^{1/2},
 \qquad \widehat C=\left(C_{60}^3/C_{20}\right)^{1/2}.
\]
Take $q=(k-1/2)/n$. The identity $(3k-1-1/2)/(3n)=q$ cancels the rate in Theorem~\ref{precise} exactly. For $C_{60}$ we start at the index $3k-1$ corresponding to the size-$20$ index $k$. The extrapolation cancels a putative $1/n$ term in $\log C_n$. We do not assume such an expansion in the theorem.

\begin{center}
\small
\begin{tabular}{lrrrrr}
\toprule
$\varphi(t)$ & $b$ & $q$ & $C_{20}$ & $C_{60}$ & $\widehat C$\\
\midrule
$t$ & 0.5 & 0.775 & 0.95325 & 0.98436 & 1.00029\\
$t$ & 0.5 & 0.875 & 0.97584 & 0.99200 & 1.00018\\
$t+t^2/2$ & 0.35 & 0.725 & 0.93187 & 0.97741 & 1.00101\\
$t+t^2/2$ & 0.35 & 0.825 & 0.96030 & 0.98673 & 1.00022\\
$e^t$ & 0.25 & 0.725 & 0.94904 & 0.98283 & 1.00018\\
$e^t$ & 0.25 & 0.825 & 0.96625 & 0.98868 & 1.00009\\
$t+0.08\sin(2\pi t)$ & 0.5 & 0.775 & 0.91495 & 0.97092 & 1.00018\\
$t+0.08\sin(2\pi t)$ & 0.5 & 0.875 & 0.93237 & 0.97703 & 1.00016\\
\bottomrule
\end{tabular}
\end{center}
All rows use $\chi=1$. We diagonalized the real symmetric matrices directly at 190 decimal digits of working precision, including log eigenvalues below $-280$. These tests concern the unit factor only. They neither verify the free-boundary assumptions nor test the term for a varying $\chi$. They give no certified error bounds.

\paragraph{Scope.}
The exponential law in Theorem~\ref{main} allows much rougher grids. Here analyticity is used to invert the poles, and the strict gap is used on the saturated grid. Additional contacts, merging edges and regimes with several free intervals are outside the proof.

\appendix
\section{A contact inside a saturated interval}\label{critical}
\begin{proposition}
At a single mass, strict free densities and four nondegenerate square-root departures do not imply (R), even for an analytic grid satisfying $b<\min_\Delta g$.
\end{proposition}
\begin{proof}
Keep ${\mathfrak a}=1/2,{\mathfrak h}=3/2$ and the arcsine measure of Section 15. Replace $f$ by
\[
 f(v)=1+\epsilon p_N(v),\qquad p_N(v)=(2N+1)v^N,\quad
 Z_0=2(1+\epsilon),\quad
 \psi(x)=\frac{1+x+\epsilon(1+x^{2N+1})}{Z_0}.
\]
Here $N$ is a large positive integer, independent of the sample size. Define $b_0=\int_{\mathfrak a}^1 f\dd\eta$, $M,\mu_0,\nu_0,T_0$ by their integral definitions in Section 15. The Cauchy transform argument used there is unchanged: only analyticity at the two edges and the mean subtraction entered it. Write $U_0$ for the unnormalized potential, chosen zero on the exterior rays.

We first give bounds uniform in $N$. We have $\int_{\mathfrak a}^1 p_N\dd\eta=O(1)$ by splitting at $3/4$, using exponential decay on the left and bounded density of $\eta$ on the right. Thus $b_0=1/2+O(\epsilon)<1$ for small $\epsilon$. For $0\le y<{\mathfrak a}$,
\[
 \frac{f(y)-M(y)}{\sqrt{({\mathfrak a}-y)({\mathfrak h}-y)}}=
 f(y)\int_1^{\mathfrak h}\frac{\dd\eta(v)}{v-y}
 -\epsilon\int_{\mathfrak a}^1\frac{p_N(v)-p_N(y)}{v-y}\dd\eta(v).
\]
The first term is bounded below by $1/(2{\mathfrak h})$. The second integral is bounded uniformly even for $0\le y\le {\mathfrak a}+1/16$, by the derivative bound on $[0,3/4]$ and separation on $[3/4,1]$. This proves strictness and the positive inner coefficient. It also bounds the coefficient of $\epsilon$ in $M$ in the center. For $y>{\mathfrak h}$ use
\[
 b_0-M(y)=\int_{\mathfrak a}^1 f(v)\left(1-\frac{\sqrt{(y-{\mathfrak a})(y-{\mathfrak h})}}{y-v}\right)\dd\eta(v).
\]
The bracket lies in $(0,1)$ and is $O(1/y)$ at infinity uniformly in $v$. This gives both strict bounds, the nonzero square-root deficit from the formula for $M$, and an $O((1+x^2)^{-1})$ bound on the coefficient of $\epsilon$ in $\nu_0$.

Put $D_\epsilon(x)=U_0(0)-U_0(x)=D^{(0)}(x)+\epsilon D^{(1)}(x)$ for $\sqrt {\mathfrak a}\le x\le1$. For $y=x^2$ in $({\mathfrak a},1)$ the same principal value computation gives
\[
 D_\epsilon'(x)= f(y)\arctanh(\mathfrak d(y)/(1-{\mathfrak a}))
 -\pi\epsilon \mathfrak d(y)\int_{\mathfrak a}^1\frac{p_N(v)-p_N(y)}{v-y}\dd\eta(v).
\]
Thus $D^{(0)}>0$ away from $\sqrt {\mathfrak a}$, and near $\sqrt {\mathfrak a}$ the ratio $D_\epsilon(x)/(x-\sqrt {\mathfrak a})^{3/2}$ has a strictly positive continuous limit bounded away from zero uniformly for small $\epsilon$. At the other end, for fixed $N$ the derivative tends to positive infinity. But
\[
 D^{(1)}(1)=-\sum_{j=1}^{2N+1}\frac1j+O(1).
\]
Indeed integrate the first-order signed density against $\log|1-t|-\log|t|$. The bounded central coefficient and the bound on the second density give bounded contributions. The negative saturated interval has bounded kernel and bounded mass. On the positive saturated interval the $\log t$ part is bounded, and extending the $\log(1-t)$ integral down to zero costs $O(1)$. The remaining integral is $(2N+1)\int_0^1 t^{2N}\log(1-t)\dd t$, giving the displayed sum by integration of the logarithmic series.

For fixed large $N$ the ratio $D^{(1)}/D^{(0)}$ extends continuously to the closed interval by the edge expansion. Choose
\[
 \epsilon_*=-1/\min_{[\sqrt {\mathfrak a},1]}(D^{(1)}/D^{(0)}).
\]
It is positive and $O(1/\log N)$. Now $D_{\epsilon_*}\ge0$, with an additional zero. It cannot arise from the limiting ratio at the inner edge by the uniform positive coefficient. It cannot be at $1$, since the positive derivative near $1$ would give negative values just to its left. The interior zero is an isolated contact by real analyticity. Symmetry gives its partner.

To check that these are equilibrium charges, $U_0$ decreases strictly on $(1,\sqrt {\mathfrak h})$ by the positive integral for $\Re T_{0,+}$ after the constant principal value cancels. For $\epsilon=0$ its minimum on the grid is therefore $U_0(1)>0$. The coefficient of $\epsilon$ in the potential is uniformly bounded below there. Indeed the bounded central and decaying second densities give bounded logarithmic integrals, and the two nonnegative peaks together contribute at least $-2\log 2$ by their mass. Thus $U_0>0$ on the grid for large $N$ at $\epsilon_*$. Together with $D_{\epsilon_*}\ge0$ this gives precisely the variational inequalities of Section 15. The normalized mass is less than one by the central deficit and exceeds $q_*$ by the positive potential level. The inverse of $\psi$ is analytic with positive derivative. This proves the proposition.
\end{proof}
The example concerns the strict inequality used in the contour argument. It does not decide the eigenvalue asymptotics at the extra contacts.

\section{Independent proof on the uniform grid via the circular unitary ensemble}\label{relative}
Let $P$ be the normalized uniform matrix of Section~\ref{uniform}. We work with $0<b<1$ fixed. The normalization matters since scaling the weights by a constant scales all eigenvalues by its square.

\begin{theorem}\label{sharp}
For every compact $D\subset(b,1)$, uniformly for $k/n\in D$,
\[
 \lambda_k(P)=\exp\{-nS((k-1/2)/n)\}\bigl(1+O_{b,D}(n^{-1})\bigr).
\]
\end{theorem}
The proof determines the index by counting zeros. No choice of a phase in a WKB approximation is required. We make no priority claim for the relative estimate.

\subsection{A count on the unit circle}
Write $E=\{e^{i\theta}:|\theta|\le\pi b\}$, and let $F$ be the complementary arc. Use angular probability measure $dm=d\theta/(2\pi)$. The squared Vandermonde density
$n!^{-1}\prod_{i<j}|z_i-z_j|^2$ relative to $dm^{\otimes n}$ gives probabilities $p_j$ of exactly $j$ points on $E$. Expanding the two Vandermonde determinants and integrating each variable against $(\ind_F+z\ind_E)dm$ gives
\[
 \sum_{j=0}^n p_jz^j=\det(I-P+zP).
\]
At $z=1$ this also verifies normalization. Every nonzero polynomial has positive squared norm on both arcs, hence $0<P<I$. The zeros are $-1/r_i$ with $r_i=\lambda_i/(1-\lambda_i)$ decreasing. Newton's inequalities give log concavity of the positive coefficients $p_j$.

Let $J(v)$ denote the minimum unit-circle logarithmic energy at mass $v$ on $E$ and $1-v$ on $F$. We can retain endpoints on both closed labelled arcs since finite energy excludes atoms. For $b<v<1$ use $B_0$ from Section~\ref{uniform} at $q=v$. The symmetric probability $\gamma_v$ with image under $x=-\cos\theta$ of density
\[
 h(x)=\pi^{-1}P(x)\ind_{[-1,a]\cup[B_0,1]}(x)
\]
is the minimizer. Here $P(x)$ is the scalar integrand of Section~\ref{uniform}. This equilibrium also occurs in \cite[Remark 2.4]{CC}. Indeed,
\[
 G(z)=\frac{z-B_0}{\sqrt{(z+1)(z-a)}\sqrt{(z-B_0)(z-1)}}
\]
with each radical asymptotic to $z$ has jump $-2\pi i h$ and leading term $1/z$. Cauchy's formula around the cuts (endpoint contributions vanish) identifies it as the Cauchy transform of $h$ of mass one. The right interval has mass $L_1/\pi=1-v$.

For $U_v(z)=-\int\log|z-w|\dd\gamma_v(w)$, pairing conjugate points gives
$2U_v=-\int\log(2|x-y|)h(y)\dd y$. The real part of $G_+$ vanishes inside the cuts, so the potential is constant there, with values $u_E,u_F$ respectively. In the gap $(2U_v)'=-G<0$. Thus
\[
 2(u_E-u_F)=L_3=S(v).
\]
The function $2U_v+S(v)\ind_F$ attains its minimum on the support, with a strict gap elsewhere on the labelled arcs. Expanding the energy and using strict positivity on nonzero neutral charges by the circle Fourier series proves uniqueness, even for nonsymmetric competitors. It proves both the fixed-mass minimum and the unrestricted minimum with the indicated field. In particular $J(w)\ge J(v)+S(v)(w-v)$. Interchanging $v,w$ gives $J'=S$. Section~\ref{uniform} yields smoothness and $J''=\pi L_4/L_2>0$.

\subsection{Relative localization}
Fix $q_0\in(b,1)$ and a small closed interval $D_0$ about it. Choose a closed arc $F_0$ centred at $-1$ with half-width strictly between $\max_{v\in D_0}\arccos B_0(v)$ and $\pi(1-b)$. Write $p_j^0$ for the same probability with all $F$ points required to lie in $F_0$, with no renormalization. We claim
\begin{equation}\label{loc}
 0\le1-p_j^0/p_j\le C e^{-cn},\qquad j/n\in D_0.
\end{equation}
On the closure of the removed part on the $F$ side, $U_v\ge u_F(v)+\Delta_0$ for some common $\Delta_0>0$. Indeed the angular density on the support is $(2\pi)^{-1}\sqrt{|(x-B_0)/(x-a)|}$ relative to $d\theta$. Its $L^{3/2}$ norm is uniformly bounded, so truncation of the logarithm gives joint continuity of the potentials.

Take a sequence $j/n\to v\in D_0$ and assign $j$ labels to $E$, the rest to $F$. Under this conditional law the empirical probability lies outside any fixed weak neighbourhood of $\gamma_v$ with probability at most $e^{-c_1n^2}$ for large $n$. To see the upper bound for the unnormalized integral, put $L_M(z,w)=\max(\log|z-w|,-M)$. With empirical probability $\gamma_n$, the log squared Vandermonde is bounded by
\[
 n^2\iint L_M\dd\gamma_n\dd\gamma_n+nM.
\]
Take a convergent subsequence of near-maximizing empirical measures on the two closed labelled arcs, then let $M\to\infty$. Outside the neighbourhood the limiting upper exponent divided by $n^2$ is strictly below $-J(v)$ by compactness and uniqueness.

For the denominator take as trial probabilities the normalized restrictions $\gamma_E,\gamma_F$ of $\gamma_v$ to the two arcs. Write $l_{ij}$ for their pairwise means of the log distance and $h_i=\int\log(d\gamma_i/dm)\dd\gamma_i$. Restrict integration to their supports and apply Jensen's inequality after dividing by the product density. The logarithm of the labelled integral is at least
\[
 j(j-1)l_{EE}+2j(n-j)l_{EF}+(n-j)(n-j-1)l_{FF}
 -jh_E-(n-j)h_F.
\]
All quantities are finite by the density bound, and division by $n^2$ gives limit $-J(v)$. This proves the conditional concentration.

Remove one $F$ label. The empirical probability ${\widehat\gamma}$ of the other points differs by at most $2/n$ in bounded Lipschitz distance from the full probability. Given these points the removed label has density proportional on $F$ to $\exp(2(n-1)f_{\widehat\gamma}(z))$, where $f_{\widehat\gamma}(z)=\int\log|z-w|\dd{\widehat\gamma}(w)$. Choose a fixed subarc ${\mathcal J}$ of positive length inside the occupied part of $F_0$ at $v$. For ${\widehat\gamma}$ sufficiently close to $\gamma_v$,
\[
 \sup_{F\setminus F_0}f_{\widehat\gamma}\le-u_F-3\Delta_0/4,\qquad
 \frac1{m({\mathcal J})}\int_{\mathcal J} f_{\widehat\gamma}\dd m\ge-u_F-\Delta_0/4.
\]
For the first bound, $L_M$ majorizes the logarithm and its integrals against $\gamma_v$ converge uniformly by H\"older's inequality. For fixed $M$ the family $L_M(z,\cdot)$ is compact in the uniform norm. For the second bound the arc average of the logarithm is continuous and bounded as a function of $w$ by uniform integrability. Jensen's inequality on ${\mathcal J}$ and a union bound now give
\[
 1-p_j^0/p_j\le(n-j)\left(\frac{m(F)}{m({\mathcal J})}e^{-(n-1)\Delta_0}+e^{-c_1n^2}\right).
\]
Failure of a uniform positive exponential rate would give a sequence with rate tending to zero and a convergent subsequence of fillings, contradicting this argument.

\subsection{Fixed filling fractions}
Rotate so the pole of $x=\tan(\theta/2)$ lies in a removed open gap. The two remaining arcs map to disjoint compact intervals $D_E,D_F$. Put $s_0=S(q_0)$ and $V(x)=\log(1+x^2)+s_0\ind_{D_F}(x)$. Let $Z_{n;j,n-j}$ denote the integral of the squared real Vandermonde with weight $\prod_i e^{-nV(x_i)}\dd x_i$ on $D_E^j\times D_F^{n-j}$. Since
\[
 |z_i-z_j|=\frac{2|x_i-x_j|}{\sqrt{1+x_i^2}\sqrt{1+x_j^2}},\qquad
 dm=\frac{dx}{\pi(1+x^2)},
\]
each variable receives power $-n$ and
\[
 p_j^0=\frac{2^{n(n-1)}}{\pi^n n!}e^{n(n-j)s_0}
 \binom nj Z_{n;j,n-j}.
\]
We apply Borot and Guionnet \cite[Theorem 1.4, (1.14)--(1.15)]{BG} at inverse temperature two. The binomial is already included in their expansion. We check the hypotheses. The domain is compact and $V$ extends analytically on disjoint neighbourhoods avoiding $\pm i$, with no dependence on $n$. The chord identity carries the unrestricted equilibrium at field $s_0\ind_F$ into that for $V$, with fillings $q_0,1-q_0$. The effective potential is strictly larger off the support in the retained domain. The first interval is fully occupied with inverse square-root singularities at its two boundary points. The second cut lies strictly inside the second interval and has two square-root zeros. The angular density above is regular and positive at angles $0,\pi$ in the original coordinates. The coordinate change preserves these edge types and the positive analytic factors. This verifies regularity and off-criticality.

At nearby fixed fillings $v=j/n$ the minimizer still fits in the retained arcs. By the chord identity the leading free energy coefficient is $-J(v)-\log 2-(1-v)s_0$. The linear coefficient is $\log(2\pi/e)$ since the entropy coefficient vanishes and there is no first potential correction. The power in (1.14) is $1/6$ for two hard and two soft endpoints. Substitution, Stirling's formula and \eqref{loc} give
\begin{equation}\label{fixed}
 \log p_j=-n^2J(v)-\tfrac13\log n+H(v)+O(n^{-1})
\end{equation}
with smooth $H$ locally. In particular there is no linear term depending on $v$. A finite cover by smaller neighbourhoods gives uniform estimates with room for $|j-k|\le n^{1/5}+1$ on $D$. The field is fixed in each neighbourhood.

\subsection{Indexing the zero}
We give the quantitative version of the coefficient argument in \cite[Proposition 9.1]{Z20}. With $v=k/n$, $\Lambda(v)=S'(v)$, $\varrho=e^{-\Lambda(v)}$ and ${\mathcal Q_k}=p_k/p_{k-1}$, subtraction in \eqref{fixed} gives
\[
 \log {\mathcal Q_k}=-nS(v)+\Lambda(v)/2+O(n^{-1})=-nS((k-1/2)/n)+O(n^{-1}).
\]
The Laurent polynomial
\[
 F_n(w)=\sum_{\ell=-k}^{n-k} c_\ell w^\ell
 =\frac{{\mathcal Q_k}^k w^{-k}}{p_k}\det(I-P+(w/{\mathcal Q_k})P),\qquad
 c_\ell=\frac{p_{k+\ell}}{p_k}{\mathcal Q_k}^{-\ell}
\]
has $c_0=c_{-1}=1$. For $|\ell|\le {L_0}+1$, ${L_0}=\lfloor n^{1/5}\rfloor$, Taylor expansion gives
$\log c_\ell=-\Lambda(v)\ell(\ell+1)/2+O((1+|\ell|)^3/n)$.
On a fixed annulus $r\le |w|\le R_0$ put $M=\max(1,1/r,R_0)$ and $a_*=\min_D S'>0$. The total error in the window is bounded by
\[
 \frac Cn\sum_{\ell\in\mathbb Z}(1+|\ell|)^3 M^{|\ell|}
 e^{-a_*\ell(\ell+1)/2}=O(n^{-1}).
\]
Both outward ratios at $\pm {L_0}$ are at most $e^{-a_* {L_0}/2}$ for large $n$ and decrease outwards by log concavity. Even multiplied by $M$ they are less than $1/2$. Thus both tails, including those of the limiting series, are $O(e^{-cL_0^2})$. Jacobi's triple product yields
\[
 F_n(w)=\Theta_\varrho(w)+O(n^{-1}),\qquad
 \Theta_\varrho(w)=\sum_{\ell\in\mathbb Z}\varrho^{\ell(\ell+1)/2}w^\ell
 =\prod_{m\ge1}(1-\varrho^m)(1+\varrho^m w)(1+\varrho^{m-1}/w).
\]
On $|w|=\sqrt\varrho$ and $|w|=1/\sqrt\varrho$ the winding numbers of the product are $-1,0$, respectively. Only $1+1/w$ contributes on the smaller circle. The product is bounded away from zero on both contours uniformly since $\varrho$ ranges in a compact subset of $(0,1)$. Homotopy on the contours gives the same winding numbers for $F_n$. Its pole at zero has order $k$, so the respective zero counts are $k-1,k$. The intervening zero is $-{\mathcal Q_k}/r_k$ by ordering of moduli. Near $-1$ the quotient $\Theta_\varrho(w)/(w+1)$ is uniformly bounded away from zero by the product and compactness. On $|w+1|=C/n$ with $C$ large, Rouch\'e's theorem gives $-{\mathcal Q_k}/r_k=-1+O(n^{-1})$. Finally ${\mathcal Q_k}$ is exponentially small, so passing from $r_k$ to $\lambda_k=r_k/(1+r_k)$ proves Theorem~\ref{sharp}.

\paragraph{Use of AI.}
OpenAI ChatGPT and Anthropic Claude were used extensively in developing and checking the mathematical arguments, drafting the manuscript and preparing numerical code.

\end{document}